\documentclass[11pt]{article}
\usepackage[letterpaper,left=1.03in,right=1.03in,top=1.04in,bottom=1.02in,headheight=14pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs,graphicx,xcolor,fancyhdr}
\usepackage{tikz}
\usepackage{listings}
\definecolor{ink}{HTML}{132E43}
\definecolor{pine}{HTML}{006962}
\definecolor{rust}{HTML}{A6401C}
\usepackage[unicode,colorlinks,linkcolor=pine,urlcolor=pine,citecolor=pine]{hyperref}
\hypersetup{pdftitle={Five first Mills numbers and a divisibility obstruction for pair coverings},pdfauthor={Jack Koch}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newcommand{\panel}[2]{\clearpage\markboth{#1}{}\noindent{\color{pine}\sffamily\bfseries\small #1}\par
\vspace{2pt}{\Large\bfseries #2}\par\vspace{4pt}}
\providecommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{1pt}}
\newsavebox{\fitbox}
\newcommand{\fit}[1]{\sbox{\fitbox}{#1}\ifdim\wd\fitbox>\linewidth
\typeout{FITTING \the\wd\fitbox\space to \the\linewidth\space at \the\inputlineno}
\resizebox{\linewidth}{!}{\usebox{\fitbox}}\else\usebox{\fitbox}\fi}
\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-12pt plus -2pt minus -2pt}{3pt}{\normalfont\large\bfseries\color{pine}}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}{-8pt plus -1pt minus -1pt}{2pt}{\normalfont\normalsize\bfseries}}
\makeatother
\begin{document}
\color{ink}\thispagestyle{plain}
\setlength{\abovedisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{4pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
\noindent{\sffamily\small\bfseries\color{pine}COMBINATORICS\hfill 26 DECEMBER 2026}\par
{\color{pine}\rule{\linewidth}{0.85pt}}\par\vspace{6pt}
{\fontsize{23}{26}\selectfont\bfseries Five first Mills numbers and a divisibility\\obstruction for pair coverings\par}
\vspace{5pt}{\large Jack Koch}\par\vspace{5pt}
\begingroup\small\textbf{Abstract.} We determine the first Mills number at 16, 17, 18, 19 and 24 labels. In the equivalent fractional matching problem, we classify all extremizers at 16 labels. Their weights imply that sixteen blocks of size $9d$ cover all pairs of a set of $31d$ points exactly when $3$ divides $d$. We also determine the covering numbers $C(58,16,2)$ and $C(76,21,2)$. The proofs combine support reductions, finite enumeration and integer certificates.\par\endgroup\vspace{6pt}
\markboth{Introduction}{}
\subsection{The extremal problem}

Consider a family of nonempty subsets of an \(n\)-element label set. Any two members must meet. Assign nonnegative real weights to the members. The load of a label is the sum of the weights of all members containing it. Under the constraint that every load is at most one, how large can the total weight be?

Write \(\nu^*(n)\) for the maximum mass over the families above. The first Mills number \(M_1(n)\) is the smallest possible maximum vertex load with total weight one. Normalizing the weights in either direction shows \(M_1(n)=1/\nu^*(n)\). This also equals the data limit \(L(n)\) in \href{https://arxiv.org/abs/2309.00213}{Hall, Horsley and Stinson, \S{}3}. The original \href{https://people.cs.uchicago.edu/~laci/students/guiduli.dir/barry-kiraly.pdf\#page=4}{Mills formulations} distinguish one-vertex coverage from the two-vertex union problem.

\textbf{Theorem.} The five optima are as follows.

\par\medskip\begingroup\centering\small\setlength{\tabcolsep}{4.4pt}\renewcommand{\arraystretch}{1.15}
\fit{\begin{tabular}{@{}lrrr@{}}\toprule
Labels \(n\) & \(\nu^*(n)\) & \(M_1(n)=L(n)\) & Minimum edge size \\
\midrule
16 & \(31/9\) & \(9/31\) & 4 \\
17 & \(46/13\) & \(13/46\) & 4 \\
18 & \(11/3\) & \(3/11\) & 4 \\
19 & \(65/17\) & \(17/65\) & 4 \\
24 & \(13/3\) & \(3/13\) & 5 \\
\bottomrule\end{tabular}}\par\endgroup\medskip

The last column gives the minimum size allowed in a strict counterexample. It follows by summing the loads on an edge. Each edge meets all sets, so this sum dominates the total mass. This observation makes it possible to enumerate just the smallest sets and then use dual weights to control \emph{all} their possible extensions.

\subsection{Why the sizes of the blocks matter}

Let \(C(v,k,2)\) denote the fewest blocks of size \(k\) needed to cover every pair of \(v\) points, with \(2\le k\le v\). Given a covering by at most \(n\) blocks, replace each point by the set of labels of blocks containing it. The resulting patterns intersect. Give each one weight equal to its multiplicity divided by \(k\). This proves \(v/k\le\nu^*(n)\).

Conversely, the maximum is attained on a rational polytope for some one of finitely many possible families. A rational extreme optimizer therefore exists. Choose a common denominator \(k\ge2\). Make \(k w_e\) copies of each edge \(e\) and, for each label, a block of the copies whose edges contain it. These blocks, enlarged if necessary, give a pair covering on \(k\nu^*(n)\) points. Thus the best ratio is attained. A prescribed denominator can still be impossible, as the sixteen-label classification shows.

For a second application, \href{https://github.com/morganb180/ai-covering-designs/blob/e4ecb087c2def43328f7640240eb39cb42caee12/pair-covering-exact-values/preprint/main.tex\#L368-L373}{Brown\textquotesingle s two conjectured values} are correct. We have \(C(58,16,2)=C(76,21,2)=18\). Indeed \(13\cdot58>46\cdot16\) and \(13\cdot76>46\cdot21\). The corresponding upper designs are in \href{https://doi.org/10.5281/zenodo.24119701}{the La Jolla archive}. The extracted witnesses retain individual credits and were checked directly on each pair.

\subsection{The common reduction}

Fix a support and take an extreme matching maximizing its mass, discarding zero coordinates. The columns of the vertex-edge incidence matrix restricted to tight vertices are linearly independent. A nonzero relation would permit small feasible perturbations in both directions. In particular the new support has at most \(n\) edges. If there are \(n\), every vertex is tight. At capacity \(B\), let \(s_x\) be the slack of vertex \(x\), \(w_e\) a weight and \(T\) the total. For each edge \(e\), \[(|e|-1)w_e + \sum_{f\ne e}(|e\cap f|-1)w_f
       +\sum_{x\in e}s_x = B|e|-T.\] This follows by summing the loads on \(e\). All terms on the left are nonnegative. See \href{https://users.renyi.hu/~furedi/PUBS3/furedi_084_covering_pairs_JCTA_1990.pdf}{Füredi, J. Combin. Theory Ser. A 54 (1990), 248--271, \S{}7} and \href{https://doi.org/10.5281/zenodo.24997514}{Brown (2026), \S{}2} for the support and deficit arguments informing the calculations.

A dual certificate gives nonnegative prices \(y_x\) with sum at least one on every allowable edge. Multiplying the capacity inequalities by these prices and summing proves \(T\le B\sum_x y_x\). Prices may depend on the selected small edges. Where no single vector suffices, one can distinguish the presence or absence of extra edges. Completeness of that split, coverage of every remaining extension, and exact rational price checks are separate obligations in each case.

\subsection{How the arguments fit together}
Part I retains equality throughout. This is essential to the divisibility
question, where the possible denominators of optimal weights matter.
Part II rules out strict improvements using the four-element members
of a putative counterexample. In Part III these are replaced by five-element
members. A deletion argument reduces the last search to thirteen of them.
Each part numbers its formulas and lemmas locally. The final section
explains how to check the certificates.
\panel{Part I}{Sixteen labels and all cases of equality}
\textbf{Theorem.} In a pairwise intersecting family of nonempty subsets of at most sixteen labels, give each set a nonnegative real weight so that the total on each label is at most one. The greatest possible total weight is \(31/9\). Consequently the first Mills number for sixteen labels is \(M_1(16)=9/31\).

\textbf{Classification.} Discard edges of weight zero and combine repeated edges. All equality cases in the mass bound have the following form up to relabeling. All sixteen labels must be used. Partition twelve vertices into four triples \(A,B,C,D\), and call the four remaining vertices \(E\). Label each triple by \(\mathbb F_3\). Take the nine edges \[\{A_x,B_y,C_{x+y},D_{x-y}\}\qquad (x,y\in\mathbb F_3)\] of weight \(5/27\) each. Assign the three perfect matchings of the complete graph on \(E\) bijectively to \(A,B,C\). Choose nonnegative numbers \(z_i\) for \(i\in E\) with \(\sum z_i=4\). Add the following edges.

\begin{itemize}
\tightlist
\item
  For each pair \(ij\) of \(E\), join it to its assigned triple with weight \((1+(z_i+z_j)/2)/9\).
\item
  Give \(D\cup(E\setminus\{i\})\) weight \(z_i/9\).
\end{itemize}

In particular for \textbf{every positive integer} \(d\), \[C(31d,9d,2)=
 \begin{cases}
 16 & 3\mid d,\\
 17 & 3\nmid d .
 \end{cases} \tag{A}\]

The terminology follows \href{https://people.cs.uchicago.edu/~laci/students/guiduli.dir/barry-kiraly.pdf\#page=4}{Guiduli and Király, p. 4} and \href{https://arxiv.org/html/2309.00213\#S3}{Hall, Horsley and Stinson, \S{}3}. The latter also identify the reciprocal of the maximum mass with the data limit \(L(16)\). Related December 2026 manuscripts treat \href{https://hexagonmath.org/2612.04550v1}{fourteen labels}, \href{https://hexagonmath.org/2612.04153v2}{uniqueness there}, \href{https://hexagonmath.org/2612.04552v1}{integer capacities there} and \href{https://hexagonmath.org/2612.04150v2}{fifteen labels}. The \href{https://doi.org/10.5281/zenodo.24119701}{November 10, 2026 La Jolla archive} includes the 55-point, capacity-16 design of de Heer and Muir, of ratio \(55/16\). These comparisons do not establish priority.

\subsection{1. The construction}

Partition twelve labels into triples \(A,B,C,D\) indexed internally by \(\mathbb F_3\), and call the other four labels \(E\). Take all nine patterns \[p_{xy}=\{A_x,B_y,C_{x+y},D_{x-y}\}\] of weight \(5/27\). Assign the three perfect matchings of \(E\) in any order to \(A,B,C\). Fix \(i\in E\). Join each matching pair to its assigned triple with weight \(1/3\) if it contains \(i\), and \(1/9\) otherwise. Finally take \(D\cup(E\setminus\{i\})\) of weight \(4/9\). Two different plane patterns meet once. The only disjoint pairs of \(E\) are complementary, and those use the same triple. All remaining intersections follow from the displayed forms. Each label has load one and the total is \(31/9\). Multiplication by 27 gives 93 points.

\subsection{2. Reductions valid at equality}

Fix the positive support of any example of mass at least \(31/9\). Pad to sixteen labels. Maximize the total on this support and take an extreme maximizer, retaining just its positive edges. Their number is at most the number of tight vertex constraints. Otherwise there is a nonzero perturbation preserving all tight loads, feasible in both directions for small amplitude. Thus there are at most sixteen edges, and with sixteen every label is tight. Each edge must have size at least four since its total load dominates the mass.

Scale capacities to 27. Let \(W=93+\delta\) with \(\delta\ge0\), let \(w_p\) be the scaled weights and \(s_x\) the unused capacities. For every edge \(p\) of size \(j\), summing its loads and subtracting \(W\) gives \[(j-1) w_p + \sum_{q\ne p}(|p\cap q|-1)w_q+
 \sum_{x\in p}s_x=27j-W. \tag{1}\] All terms on the left are nonnegative. Call edges of size four \emph{fours} and all the others \emph{large}. Write \(t\) for the number of fours, \(r_5\) for the number of fives, \(D_0=\sum_{p\ {\rm four}}(5-w_p)\), \(H=\sum_{q\ {\rm large}} w_q\), \(P=\sum_{q\ {\rm large}}(|q|-5)w_q\) and \(S=\sum_x s_x\). Counting weights and incidences gives \[H=93+\delta-5t+D_0,\qquad H+P+S=60-4\delta.\] In particular \[D_0+P+S+5\delta=5t-33,\qquad
 126-10t+2D_0+6\delta+S=H-P\le r_5(21/2-\delta/4). \tag{2}\] Indeed, sixes contribute zero to \(H-P\), and larger sizes contribute negatively. By (1), \(5-w_p\ge\delta/3\) on fours. Hence \(t\ge7\) and \(\delta\le3(5t-33)/(t+15)\).

\textbf{Load bound.} At a label \(x\) let \(A_0\) be the total weight of fours through \(x\), and let \(h_y\) count the weight of these containing \(y\ne x\). Then \(\sum h_y=3A_0\). Multiply (1) for each such four by its weight and sum, dropping edges outside this subfamily and the slacks. The diagonal term is \(3w_p^2\) and the off-diagonal terms count shared labels other than \(x\). Thus \[9 A_0^2\le15\sum_{y\ne x} h_y^2\le15(15-\delta)A_0.\] In particular \(A_0\le25\). Every tight label belongs to some large edge. This eliminates \(t=16\).

For \(t=15\) the one necessary large edge has weight \(H\ge18\), hence size at most seven by \(H+P\le60\), while (1) bounds its weight by 16. For \(t=14\), at most two large edges occur. If both sizes are at most six, their weights are each at most \(69/5\). If one size is at least seven, charge a third of \(H+P\) first. The other edge contributes at most \(\max(0,(2/3)(21/2),(1/3)(69/5))=7\) beyond that charge. Thus \(H\le138/5\), so \(D_0\le23/5\).

For \(11\le t\le13\) we have \(r_5\le15-t\). Indeed \(r_5=16-t\) would give \(S=P=0\) and \(60-4\delta\le(16-t)(21/2-\delta/4)\), impossible at or below the bounds \(33/13,3,24/7\) for \(\delta\), respectively. For \(t=10\), at most five fives give \(D_0\le53/4\) by (2). In the remaining case of six fives, all sixteen labels are tight, hence are covered by the fives by the load bound. \textbf{Some label lies in three fives.} Otherwise 30 incidences on 16 covered labels would give only 14 double labels to meet the 15 pairs of fives. The three fives have total weight at least \[60-4\delta-3(21/2-\delta/4)=57/2-13\delta/4,\] which is at most 27. Thus \(\delta\ge6/13\) and \(D_0=17-5\delta\le191/13\).

The two inequalities in (2) and these observations give the following upper bounds. No degree cut is imposed.

\par\medskip\begingroup\centering\small\setlength{\tabcolsep}{4.4pt}\renewcommand{\arraystretch}{1.15}
\fit{\begin{tabular}{@{}lrrrrrrrr@{}}\toprule
\(t\) & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 \\
\midrule
\(D_0\) cap & 2 & 7 & 12 & \(191/13\) & 13 & \(51/4\) & \(25/2\) & \(23/5\) \\
representatives in replay & 5 & 128 & 2674 & 4612 & 93 & 7 & 1 & 0 \\
\bottomrule\end{tabular}}\par\endgroup\medskip

\subsection{3. Finite lemma and its verification}

\textbf{Finite lemma.} Under the caps above, either the scaled mass is strictly less than 93 or the four-sets are the nine \(p_{xy}\) and, up to relabeling, the prices \[y=(7^9,6^3,3^4)/27\] on \(A\cup B\cup C,D,E\) respectively cover every edge. Here exponents denote repetition. A cover means \(\sum_{x\in p} y_x\ge1\) for every \(p\), with all \(y_x\ge0\). A cover of cost \(\sum_x y_x\) bounds the scaled mass by \(27\sum_x y_x\), by multiplying the capacity inequalities and adding. The displayed cover has cost \(31/9\).

The sixteen-label verifier checks this lemma and both constructions. It also includes nine negative controls.

\textbf{Coverage of the search.} Start with one four and adjoin any new four meeting all previous ones. Unused labels can always be added in order. Merge only equal sorted multisets of nonzero vertex incidence words after ordering the rows, with the row count included. Equal words give an actual isomorphism by matching columns and restoring unused labels. An imperfect choice of row order could retain extra copies without losing a case. This is why the proof needs no assertion of uniqueness of the representatives.

For any partial family, put \(r_{ij}=|p_i\cap p_j|-1\) off the diagonal, \(r_{ii}=0\), \(R_i=\sum_j r_{ij}\) and \(d_i=5-w_i\). Equation (1) implies \(3d_i+\sum_j r_{ij}d_j\ge5R_i\) even after dropping all other edges. Thus for any nonnegative vector \(a\), \[D_0 \ge 5\sum_i \left(R_i a_i -
       \max(0,3a_i+\sum_j r_{ij}a_j-1)\right). \tag{3}\] This follows by multiplying the rows by \(a_i\), using \(0\le d_i\le5\). The enumerator discards a branch only if (3) \textbf{strictly exceeds} the cap. A numerical simplex routine suggests \(a\). The proof test reconstructs the right side with nonnegative integers over \(10^9\), checked independently of simplex feasibility or optimality. With at most 14 rows, \(R_i\le26\) and each numerator at most \(10^{12}\), even the cross-products are below \(10^{17}\) in signed 64-bit arithmetic. Failure to find a certificate keeps a branch. Missing cases, unused certificates and changes to final counts are fatal. One control recompiles a deliberately broken enumerator that discards every extension. Another removes a price certificate.

For 7,516 representatives the prices give a strict cover of all listed fours and \textbf{every} subset of size at least five meeting them all. Each line contains the number of fours, their bit masks, a positive denominator and sixteen nonnegative numerators. The verifier checks all \(2^{16}\) masks per line. Price denominators are at most \(10^{12}\). Four exceptions are emitted and checked against literal input families by the split verifier.

\textbf{Three affine families.} Use \(p_{xy}\) in lexicographic order, deleting the first zero, one or two. Record which of the 24 test edges \(X\cup P\) are present, with \(X\) a triple and \(P\) a pair in \(E\). For each pair of complementary pairs, either neither occurs, one occurs on a nonempty subset of the four triples, or both occur on just one common triple. Thus there are \((1+2\cdot15+4)^3=42,875\) states. This counts actual presence, without enlarging a family to a maximal one.

For each proposed price vector, enumerate all underpriced large edges meeting the fours. An underpriced test edge must be absent. For any other underpriced edge require the presence of a test edge disjoint from it. These sufficient conditions are tested on every state, also allowing actual permutations preserving the four-set family and mapping triples to triples. The union covers all states. Each price vector covers the fours. All costs are strictly below \(31/9\) except the displayed one on the full plane.

\textbf{Remaining family.} Its eight masks, numbering the bits from zero, are \(15,23,225,1793,\allowbreak 2338,4674,5156,2692\). Test the three sets \(\{3,4,5,9,v\}\) with \(v=13,14,15\). If all are absent the first price vector gives a strict cover. Otherwise permute unused labels to take \(v=15\) present. Every other edge must meet this set. The second price vector has cost \(31/9\) but charges this positive-weight edge \(19/18\), so the mass bound is again strict.

This proves the finite lemma. The construction in \S{}1 attains the resulting bound. We now classify all optimizers.

\subsection{4. Solving the remaining face}

The input from \S{}3 is an extreme solution of mass \(31/9\) with precisely the nine displayed fours and a cover of all its edges by the following prices. Use the labels of the classification above. The prices, in units of \(1/27\), are 7 on \(A,B,C\), 6 on \(D\), and 3 on \(E\). They are all positive. Hence all vertex loads equal one and every positive edge has price exactly 27 in these units. If it contains \(a,b,c\) vertices from the three price groups respectively, then \(7a+6b+3c=27\), so \(a=0\) or 3. Besides the nine four-sets, the only possibilities are three vertices from \(A,B,C\) plus two from \(E\), or all of \(D\) plus three from \(E\). To meet every four-set, three vertices from \(A,B,C\) must be one whole triple. Each vertex covers three of the nine edges, and two vertices from distinct triples cover a common edge.

Let \(u\) be the total weight of the four-sets in the original unit normalization. On each triple all its vertices have equal load from the four-sets, because every larger edge uses the whole triple or none of it. That load is \(u/3\). Summing those loads on a four-set of weight \(w\) gives \(4u/3=u+3w\), as any two distinct four-sets meet once. Thus each has weight \(u/9\). Each triple carries total larger-edge weight \(1-u/3\). The four vertices in \(E\) have total load \(4=9(1-u/3)\), so \(u=5/3\).

Scale the larger-edge weights by nine. Each triple now has larger-edge mass four. Let \(z_i\) be the weight on the edge omitting \(i\) from \(E\) and using \(D\). The six pairs of \(E\) have total mass twelve and give each \(i\) load \(5+z_i\). Write \(s_{ij}\) for the aggregate mass on \(ij\). For a complementary pair \(kl\), \[s_{ij}-s_{kl}=(5+z_i)+(5+z_j)-12=z_i+z_j-2.\] If one of the two pairs is absent, their combined mass is at most two. If both occur, they must use the same triple because disjoint pairs at different triples would not intersect. In fact \textbf{all} occurrences of either use that triple by comparison with the other. Their combined mass is at most four. Since the three complementary pairs together carry twelve, all three attain four and must use distinct triples. Solving gives \(s_{ij}=1+(z_i+z_j)/2\), as asserted.

\subsection{5. Restoring any dropped edges}

All optimal supports contain a subsystem as above. In particular the nine four-sets, all six pairs with assigned triples and at least one edge using \(D\) and three vertices of \(E\) are present. We show the same prices cover every set meeting this subsystem, with equality only on the listed edges.

At least three vertices of the twelve are needed to meet the nine four-sets. If exactly three occur they form one whole triple. For \(A,B,C\), to meet the two other perfect matchings at least two vertices of \(E\) are necessary, and at equality that pair must belong to the matching of the chosen triple. For \(D\), meeting all six pairs takes at least three vertices of \(E\). This proves the price assertion in this case. With four or more of the twelve, a price at most 27 requires exactly four and none of \(E\) (three from \(D\) and one other cost 25, so even a single extra vertex is too much). Meeting the six forced larger edges without using \(E\) requires a representative from each of \(A,B,C\). Missing \(D\) would give price \(4\cdot7=28>27\). Thus each triple is represented exactly once. Choosing one from each gives four lines of the affine plane, one in each direction. They cover its nine points only if concurrent: if three are concurrent and the fourth misses that point, the fourth meets the other three in three distinct points, giving union size seven. With no triple concurrence the union has size six by inclusion-exclusion. The concurrent choices are the original nine edges.

Complementary slackness now applies to the entire original optimizer. It has the announced form, with its own parameters \(z_i\). Conversely the listed edges intersect and the weights give unit loads at each vertex and total \(31/9\), by substitution. This classifies weighted positive supports, allowing arbitrary zero-weight edges compatible with intersection. It does not assert a unique extremizer.

\subsection{6. Covering numbers}

A pair covering by at most 16 blocks of capacity \(9d\) on \(31d\) points assigns to each point its set of incident block labels. These nonempty patterns intersect. Giving each pattern its multiplicity divided by \(9d\) yields equality in the mass bound. All 16 labels must therefore be used, and each of the nine four-sets has multiplicity \(9d\cdot5/27=5d/3\). Hence \(3\mid d\). When \(3\mid d\) take one \(z_i=4\) and the others zero, and multiply every unit-normalized weight by \(9d\). The resulting integers define a covering with 16 blocks, each of size exactly \(9d\). When \(3\nmid d\) start from the explicit 17-block covering on 31 points and replace each point by \(d\) clones. Pairs of clones are covered too. The 17-block upper bound for \(d=1\) already appears in the \href{https://doi.org/10.5281/zenodo.24119701}{La Jolla data}. Our certificate is a separate construction. This proves (A).
\panel{Part II}{Seventeen, eighteen and nineteen labels}
\subsection{1. Three bounds from one reduction}

\textbf{Theorem 1 (First Mills numbers for \(n \in \{17, 18, 19\}\)).} \[\begin{aligned}
\nu^*(17) &= \frac{46}{13} \approx 3.53846154, & M_1(17) &= L(17) = \frac{13}{46} \approx 0.28260870, \\
\nu^*(18) &= \frac{11}{3} = \frac{33}{9} \approx 3.66666667, & M_1(18) &= L(18) = \frac{3}{11} \approx 0.27272727, \\
\nu^*(19) &= \frac{65}{17} \approx 3.82352941, & M_1(19) &= L(19) = \frac{17}{65} \approx 0.26153846.
\end{aligned}\] Equivalently, \(C(46, 13, 2) \le 17\), \(C(33, 9, 2) \le 18\), and \(C(65, 17, 2) \le 19\), while every integer pair \(2 \le k \le v\) satisfies: \[C(v, k, 2) \le 17 \implies \frac{k}{v} \ge \frac{13}{46}, \qquad C(v, k, 2) \le 18 \implies \frac{k}{v} \ge \frac{3}{11}, \qquad C(v, k, 2) \le 19 \implies \frac{k}{v} \ge \frac{17}{65}.\]

Each of the three proofs instantiates the same parameterized scaling \((n, C, W_0, \alpha)\) with capacity multiplier \(C\), scaled target mass \(W_0 = C\nu^*(n)\), 4-set weight cap \(\alpha = (4C - W_0)/3\), 5-set weight cap \(\beta_5 = (5C - W_0)/4\), incidence surplus \(I_0 = nC - 4W_0\), and balance offset \(t_0 = W_0 - I_0 = 5W_0 - nC\). Table 1 collects these parameters alongside the resulting finite censuses and independent verification totals.

\subsubsection{\texorpdfstring{Table 1. Parameters and census totals (\(n \in \{17, 18, 19\}\))}{Table 1. Parameters and census totals (n \textbackslash in \textbackslash\{17, 18, 19\textbackslash\})}}

\par\medskip\begingroup\centering\small\setlength{\tabcolsep}{4.4pt}\renewcommand{\arraystretch}{1.15}
\fit{\begin{tabular}{@{}lrrr@{}}\toprule
Quantity & \(n = 17\) & \(n = 18\) & \(n = 19\) \\
\midrule
Scale and target & \(C = 13,\; W_0 = 46\) & \(C = 9,\; W_0 = 33\) & \(C = 17,\; W_0 = 65\) \\
Edge caps & \(\alpha = 2,\; \beta_5 = 19/4\) & \(\alpha = 1,\; \beta_5 = 3\) & \(\alpha = 1,\; \beta_5 = 5\) \\
Surplus and offset & \(I_0 = 37,\; t_0 = 9\) & \(I_0 = 30,\; t_0 = 3\) & \(I_0 = 63,\; t_0 = 2\) \\
Four-set counts & \(5 \le t \le 13\) & \(4 \le t \le 11\) & \(3 \le t \le 7\) \\
HHS baseline \(F(n)\) & \(\frac{147+\sqrt{937}}{646}\) & \(\frac{155+\sqrt{769}}{684}\) & \(\frac{163+\sqrt{577}}{722}\) \\
Connected, accepted / boundary & \(297{,}110\) / \(2{,}702{,}943\) & \(239{,}561\) / \(713{,}589\) & \(857\) / \(1{,}296\) \\
Unions / extensions & \(321{,}028\) / \(10{,}096{,}788\) & \(245{,}881\) / \(4{,}781{,}035\) & \(935\) / \(9{,}276\) \\
Strict cores & \(995{,}026\) & \(604{,}603\) & \(6{,}027\) \\
Catalog size & \(998{,}770\) & \(610{,}367\) & \(6{,}027\) \\
Inclusive cores & \(1{,}077{,}682\) & \(734{,}462\) & \(6{,}561\) \\
Boundary extras & \(3{,}744\) & \(5{,}764\) & \(0\) \\
Tree nodes & \(4{,}820\) & \(52{,}998\) & \(25{,}227\) \\
Permutations & \(3{,}327\) & \(157{,}995\) & \(63{,}437\) \\
Maximum price & \(46/13\) & \(11/3\) & \(65/17\) \\
\bottomrule\end{tabular}}\par\endgroup\medskip

\subsection{\texorpdfstring{2. Attaining Constructions and Witness Attribution (\(\nu^*(n) \ge W_0/C\))}{2. Attaining Constructions and Witness Attribution (\textbackslash nu\^{}*(n) \textbackslash ge W\_0/C)}}

Each lower bound \(\nu^*(n) \ge W_0/C\) (equivalently \(M_1(n) \le C/W_0\)) rests on an explicit \(n\)-edge pairwise intersecting hypergraph \(\mathcal{H}^*_n\) on \(V = \{0, \dots, n-1\}\) with positive integer multiplicities \(m_e\) (weights \(w^*_e = m_e/C\)), exact unit loads \(\sum_{e \ni v} m_e = C\) for all \(v \in V\), and total mass \(\sum_e m_e = W_0\). Replacing each edge \(e\) by \(m_e\) points and setting \(B_v := \{\text{points from } e : v \in e\}\) produces a \(C(W_0, C, 2) \le n\) covering design whose block-incidence masks recover \(\mathcal{H}^*_n\) identically. All three lower ratios come from earlier covering designs recorded in Daniel Gordon\textquotesingle s La Jolla Covering Repository (LJCR v1.2.1, November 10, 2026 archive, \href{https://doi.org/10.5281/zenodo.24119701}{\texttt{doi:10.5281/zenodo.24119701}}, CC BY 4.0); our contribution is the converse upper bound for \textbf{arbitrary} nonnegative real weights.

\subsubsection{\texorpdfstring{2.1 Order \(n = 17\): \(\nu^*(17) \ge 46/13\)}{2.1 Order n = 17: \textbackslash nu\^{}*(17) \textbackslash ge 46/13}}

\begin{itemize}
\tightlist
\item
  \textbf{Attribution:} Dualized from Karsten Schölzel\textquotesingle s 17-block covering design \(C(46, 13, 2) \le 17\) (September 1, 2012, exhaustive search, LJCR v1.2.1), regrouping points by block memberships and canonically relabeling the 17 blocks. Stored in \texttt{01\_primal\_and\_covering.json}.
\item
  \textbf{Support (\(5\) linear 4-sets of mass \(9/13\) + \(12\) five-sets of mass \(37/13\), scaled weights \(m_e = 13w^*_e\)):}

  \begin{itemize}
  \tightlist
  \item
    4-sets (\(K_{2,3}\)-dual core on \(\{0,\dots,10\}\)): \(\{0,1,2,3\}\) (\(2\)), \(\{0,4,5,6\}\) (\(2\)), \(\{0,7,8,9\}\) (\(2\)), \(\{1,4,7,10\}\) (\(1\)), \(\{2,5,8,10\}\) (\(2\)).
  \item
    5-sets: \(\{0,10,11,13,14\}\) (\(3\)), \(\{0,10,12,15,16\}\) (\(4\)), \(\{1,4,8,14,15\}\) (\(3\)), \(\{1,5,9,11,12\}\) (\(4\)), \(\{1,6,8,13,16\}\) (\(3\)), \(\{2,4,9,13,16\}\) (\(4\)), \(\{2,6,7,11,15\}\) (\(3\)), \(\{2,6,7,12,14\}\) (\(2\)), \(\{3,4,8,11,12\}\) (\(3\)), \(\{3,5,7,13,15\}\) (\(3\)), \(\{3,5,7,14,16\}\) (\(2\)), \(\{3,6,9,10,14\}\) (\(3\)).
  \end{itemize}
\item
  \textbf{Checks:} All \(\binom{17}{2} = 136\) edge pairs intersect, all 17 vertex loads equal \(13/13\), total mass is \(46/13\), all \(\binom{46}{2} = 1{,}035\) pairs are covered, and the tight LP dual on \(\mathcal{H}^*_{17}\) is \(y = (47, 38, 39, 32, 38, 39, 32, 40,\allowbreak 38, 31, 40, 24, 24, 24, 21, 21, 24)/156\) (\(\sum y = 552/156 = 46/13\)). The equality \(C(46, 13, 2) = 17\) follows from this covering and Hall--Horsley--Stinson Theorem 1.3 at \(m=16\), \(L(16) \ge F(16) = (139+\sqrt{1081})/608 \approx 0.282695 > 13/46\) (and independently by the 16-label theorem \(M_1(16) = 9/31\), Part I).
\end{itemize}

\subsubsection{\texorpdfstring{2.2 Order \(n = 18\): \(\nu^*(18) \ge 11/3\)}{2.2 Order n = 18: \textbackslash nu\^{}*(18) \textbackslash ge 11/3}}

\begin{itemize}
\tightlist
\item
  \textbf{Attribution:} Dualized from Michael Dambmann\textquotesingle s 18-block covering design \(C(33, 9, 2) \le 18\) (November 21, 2008, LJCR v1.2.1), canonically relabeled (hub of the 3-star \(\to 0\), its 9 leaves \(\to 1..9\), remaining labels \(\to 10..17\)). Stored in \texttt{01\_primal\_and\_covering.json}.
\item
  \textbf{Support (\(3\) linear 4-sets of mass \(3/9\) + \(15\) five-sets of mass \(30/9\), scaled weights \(m_e = 9w^*_e\)):}

  \begin{itemize}
  \tightlist
  \item
    4-sets (3-star): \(\{0,1,2,3\}\) (\(1\)), \(\{0,4,5,6\}\) (\(1\)), \(\{0,7,8,9\}\) (\(1\)).
  \item
    5-sets: \(\{0,10,12,16,17\}\) (\(3\)), \(\{0,11,13,14,15\}\) (\(3\)), \(\{1,4,8,14,16\}\) (\(2\)), \(\{1,5,8,10,13\}\) (\(1\)), \(\{1,5,8,11,12\}\) (\(1\)), \(\{1,6,7,10,15\}\) (\(1\)), \(\{1,6,7,11,16\}\) (\(1\)), \(\{1,6,9,13,17\}\) (\(2\)), \(\{2,4,9,10,11\}\) (\(3\)), \(\{2,5,7,14,17\}\) (\(3\)), \(\{2,6,8,12,15\}\) (\(2\)), \(\{3,4,7,12,13\}\) (\(3\)), \(\{3,5,9,15,16\}\) (\(3\)), \(\{3,6,8,10,14\}\) (\(1\)), \(\{3,6,8,11,17\}\) (\(1\)).
  \end{itemize}
\item
  \textbf{Checks:} All \(\binom{18}{2} = 153\) edge pairs intersect, all 18 loads equal \(9/9\), total mass is \(33/9 = 11/3\), all \(\binom{33}{2} = 528\) pairs are covered, and the tight LP dual on \(\mathcal{H}^*_{18}\) is \(y = (6, 4^9, 3^8)/18\) (\(\sum y = 66/18 = 11/3\)). Exactness \(C(33, 9, 2) = 18\) was already implied by Dambmann\textquotesingle s covering and \(F(17) \approx 0.274939 > 3/11\).
\end{itemize}

\subsubsection{\texorpdfstring{2.3 Order \(n = 19\): \(\nu^*(19) \ge 65/17\)}{2.3 Order n = 19: \textbackslash nu\^{}*(19) \textbackslash ge 65/17}}

\begin{itemize}
\tightlist
\item
  \textbf{Attribution:} Franco Atzeni\textquotesingle s covering design \(C(65, 17, 2) \le 19\) (August 26, 2025, LJCR v1.2.1) already established the ratio \(17/65\) (we make no claim to the lower construction). Stored in \texttt{01\_primal\_and\_covering.json} is an explicit 19-edge geometric realization obtained by deleting two lines \(L_0, L_1\) (meeting at \(Q\)) from \(PG(2, 4)\), taking one dual 4-set from each of \(L_0 \setminus \{Q\}\) and \(L_1 \setminus \{Q\}\), keeping all 12 off-line 5-sets, and adjoining 5 compatible 5-sets; isomorphism to Atzeni\textquotesingle s design was not tested.
\item
  \textbf{Support (\(2\) linear 4-sets of mass \(2/17\) + \(17\) five-sets of mass \(63/17\), scaled weights \(m_e = 17w^*_e\)):}

  \begin{itemize}
  \tightlist
  \item
    4-sets: \(\{0,1,2,3\}\) (\(1\)), \(\{0,4,5,6\}\) (\(1\)).
  \item
    5-sets: \(\{0,7,10,14,18\}\) (\(5\)), \(\{0,8,11,15,16\}\) (\(5\)), \(\{0,9,12,13,17\}\) (\(5\)), \(\{1,4,7,15,17\}\) (\(2\)), \(\{1,4,10,11,12\}\) (\(2\)), \(\{1,5,9,11,18\}\) (\(3\)), \(\{1,5,13,14,15\}\) (\(3\)), \(\{1,6,8,12,14\}\) (\(3\)), \(\{1,6,16,17,18\}\) (\(3\)), \(\{2,4,8,13,18\}\) (\(4\)), \(\{2,4,11,14,17\}\) (\(2\)), \(\{2,5,7,12,16\}\) (\(5\)), \(\{2,6,9,10,15\}\) (\(5\)), \(\{3,4,9,14,16\}\) (\(4\)), \(\{3,4,12,15,18\}\) (\(2\)), \(\{3,5,8,10,17\}\) (\(5\)), \(\{3,6,7,11,13\}\) (\(5\)).
  \end{itemize}
\item
  \textbf{Checks:} All \(\binom{19}{2} = 171\) edge pairs intersect, all 19 loads equal \(17/17\), total mass is \(65/17\), all \(\binom{65}{2} = 2{,}080\) pairs are covered, and the tight LP dual on \(\mathcal{H}^*_{19}\) is \(y = (5, 4^6, 3^{12})/17\) (\(\sum y = 65/17\)). Exactness \(C(65, 17, 2) = 19\) was already implied by Atzeni\textquotesingle s covering and \(F(18) \approx 0.267150 > 17/65\).
\end{itemize}

\subsection{3. Unified Structural Setup and Analytical Lemmas}

Fix \((n, C, W_0, \alpha)\) from Table 1, and suppose for contradiction that there exists a pairwise intersecting family \(\mathcal{H} = (V, \mathcal{E})\) of nonempty subsets on \(|V| \le n\) labels with nonnegative real weights \(w^*_e \ge 0\) satisfying \(\sum_{e \in \mathcal{E}} w^*_e > W_0/C\) and \(\sum_{e \ni v} w^*_e \le 1\) for all \(v \in V\).

\subsubsection{3.1 Basic-Feasible-Solution Support Reduction (Füredi\textquotesingle s Support Lemma)}

Pad \(V\) with isolated labels so \(|V| = n\), and merge weights on any repeated subsets so \(\mathcal{E}\) is simple. The linear program \[\max\left\{\sum_{e \in \mathcal{E}} w_e : \sum_{e \ni v} w_e + s_v = 1\;\;\forall v \in V,\; w_e \ge 0,\; s_v \ge 0\right\}\] is feasible (\(w = 0, s = \mathbf{1}\)) and bounded (\(\le n\)), so it attains its optimum (\(> W_0/C\)) at a basic feasible solution \((w^*, s^*)\). Let \(\mathcal{E}^+ := \{e \in \mathcal{E} : w^*_e > 0\}\). Linear independence of active columns in the \(n\) equality constraints implies that \(\mathcal{E}^+\) is simple and \[|\mathcal{E}^+| + |\{v \in V : s^*_v > 0\}| \le n.\] In particular, \(|\mathcal{E}^+| \le n\), and whenever \(|\mathcal{E}^+| = n\) every label load is tight (\(s^*_v = 0\) for all \(v \in V\)).

\subsubsection{\texorpdfstring{3.2 Minimum Edge Size \(|e| \ge 4\)}{3.2 Minimum Edge Size \textbar e\textbar{} \textbackslash ge 4}}

Because \(W_0/C > 3\) for all \(n \in \{17, 18, 19\}\), if some \(e_0 \in \mathcal{E}^+\) satisfied \(|e_0| \le 3\), then every \(e \in \mathcal{E}^+\) would meet \(e_0\), giving \(\sum_{e \in \mathcal{E}^+} w^*_e \le \sum_{v \in e_0} \sum_{e \ni v} w^*_e \le |e_0| \le 3 < W_0/C\), a contradiction. Thus \(|e| \ge 4\) for every \(e \in \mathcal{E}^+\).

\subsubsection{3.3 Scaling, Row Identity, and Edge Deficits}

Scale weights and slacks by \(C\): set \(w_e := C w^*_e > 0\), \(s_v := C s^*_v \ge 0\), \(S := \sum_{v \in V} s_v \ge 0\) (with \(S = 0\) whenever \(|\mathcal{E}^+| = n\)), and \(W := \sum_{e \in \mathcal{E}^+} w_e = W_0 + \delta\) with \textbf{\(\delta > 0\)}. Partition \(\mathcal{E}^+\) into \[\mathcal{F} := \{p \in \mathcal{E}^+ : |p| = 4\} \quad (t := |\mathcal{F}|), \qquad \mathcal{L} := \{q \in \mathcal{E}^+ : |q| \ge 5\} \quad (r := |\mathcal{L}| \le n - t),\] and write \(\mathcal{L}_5 := \{q \in \mathcal{L} : |q| = 5\}\) (\(r_5 := |\mathcal{L}_5|\)).

\textbf{Lemma 1 (Row Identity and Edge Caps).} \emph{For every \(p \in \mathcal{E}^+\) of size \(j = |p| \ge 4\),} \[(j - 1) w_p + \sum_{q \in \mathcal{E}^+ \setminus \{p\}} (|p \cap q| - 1) w_q + \sum_{v \in p} s_v = C j - W_0 - \delta.\] \emph{Proof.} Summing \(\sum_{q \ni v} w_q + s_v = C\) over \(v \in p\) yields \(j w_p + \sum_{q \ne p} |p \cap q| w_q + \sum_{v \in p} s_v = C j\); subtracting \(W = w_p + \sum_{q \ne p} w_q = W_0 + \delta\) gives the identity. \(\square\)

Since \(|p \cap q| \ge 1\), \(w_q > 0\), and \(s_v \ge 0\), every \(j\)-set \(p \in \mathcal{E}^+\) obeys \((j - 1) w_p + \delta \le C j - W_0\). In particular:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{4-set deficits:} Since \(4C - W_0 = 3\alpha\), every \(p \in \mathcal{F}\) satisfies \(w_p \le \alpha - \delta/3\). Defining \(d_p := \alpha - w_p\) and \(D := \sum_{p \in \mathcal{F}} d_p\), \[\frac{\delta}{3} \le d_p < \alpha \quad (\forall p \in \mathcal{F}), \qquad D \ge \frac{t}{3}\delta \ge 0 \quad (\text{strictly } D > 0 \text{ whenever } t \ge 1).\]
\item
  \textbf{5-set deficits:} With \(\beta_5 = (5C - W_0)/4\), every \(q \in \mathcal{L}_5\) satisfies \(w_q \le \beta_5 - \delta/4\). Setting \(e_q := \beta_5 - w_q \in [\delta/4, \beta_5)\), \(\rho_{qq'} := |q \cap q'| - 1 \in \{0, 1, 2, 3\}\) (by simplicity of \(\mathcal{L}_5\)), and \(\rho_q := \sum_{q' \in \mathcal{L}_5 \setminus \{q\}} \rho_{qq'}\), dropping 4-sets, \(\ge 6\)-sets, and slacks from Lemma 1 at \(j = 5\) gives \[4 e_q + \sum_{q' \in \mathcal{L}_5 \setminus \{q\}} \rho_{qq'} e_{q'} \ge \beta_5 \rho_q + \delta.\]
\end{enumerate}

\subsubsection{3.4 Global Balance Identities}

Define \(H := \sum_{q \in \mathcal{L}} w_q\), \(P := \sum_{q \in \mathcal{L}} (|q| - 5) w_q \ge 0\), and \(W_5 := \sum_{q \in \mathcal{L}_5} w_q\). Recall \(I_0 = nC - 4W_0\) and \(t_0 = W_0 - I_0 = 5W_0 - nC\).

\textbf{Lemma 2 (Global Balance).} \[H = W_0 + \delta - \alpha t + D, \qquad H + P + S = I_0 - 4\delta, \qquad D + P + S + 5\delta = \alpha t - t_0,\] \[W_5 \ge H - P = (2W_0 - I_0) - 2\alpha t + 2D + S + 6\delta.\] \emph{Proof.} Weight balance \(W_0 + \delta = W = (\alpha t - D) + H\) gives the first identity. Summing vertex loads gives \[nC - S = \sum_{v \in V} (C - s_v) = \sum_{e \in \mathcal{E}^+} |e| w_e = 4W + H + P = 4W_0 + 4\delta + H + P \implies H + P + S = I_0 - 4\delta.\] Substituting \(H\) yields \(D + P + S + 5\delta = \alpha t - (W_0 - I_0) = \alpha t - t_0\). Finally, \(H - P = \sum_{q \in \mathcal{L}} (6 - |q|) w_q = W_5 - \sum_{|q| \ge 7} (|q| - 6) w_q \le W_5\), while substituting \(H\) and \(P = \alpha t - t_0 - D - S - 5\delta\) gives \(H - P = (2W_0 - I_0) - 2\alpha t + 2D + S + 6\delta\). \(\square\)

\subsubsection{\texorpdfstring{3.5 Local Deficit Lemma (Maximum 4-Set Degree \(\Delta\))}{3.5 Local Deficit Lemma (Maximum 4-Set Degree \textbackslash Delta)}}

For a label \(x \in V\), let \(f = f_x := |\{p \in \mathcal{F} : x \in p\}|\), \(b = b_x := \sum_{p \in \mathcal{F},\, x \in p} d_p \le D\), \(s = s_x \ge 0\), and \(G = G_x := \sum_{q \in \mathcal{L},\, x \in q} w_q = C - \alpha f + b - s \ge 0\) (hence \(b \ge \max(0, \alpha f - C)\)). Write \(\Delta := \max_{x \in V} f_x\).

\textbf{Lemma 3 (Local Deficit Bounds).} \emph{Let \(x \in V\) have \(f = f_x \ge 2\). For \(y \ne x\), set \(m_y := |\{p \in \mathcal{F} : x, y \in p\}|\), \(U := \{y \ne x : m_y \ge 1\}\), \(L := \sum_{y \in U} (m_y - 1) = 3f - |U| \ge (3f - (n - 1))_+\), and \(R := (3f - (n - 5) - L)_+ \le 4\). Whenever \(b \le 2\alpha\), both strict inequalities hold:} \[3 b > f s + (2\alpha - b) L + R G \qquad \text{and} \qquad 6 b > f s + 2\alpha L + R G.\] \emph{Because \(R \le 4\) and \(R = 0\) for \(f \le 4\) (as \(n \ge 17\)), we have \((f - R) s \ge 0\) for all \(f \ge 2\). Dropping \(RG \ge 0\) when \(L\) is large or substituting \(G = C - \alpha f + b - s\) and minimizing over \(L \ge (3f - (n - 1))_+\) yields exact lower bounds \(b_x \ge b_{\min}(f)\) (strict whenever \(b_{\min}(f) > \alpha f - C\)):}

\par\medskip\begingroup\centering\small\setlength{\tabcolsep}{4.4pt}\renewcommand{\arraystretch}{1.15}
\fit{\begin{tabular}{@{}lrrrrrrrrr@{}}\toprule
Order \((n, C, \alpha)\) & \(f=4\) & \(f=5\) & \(f=6\) & \(f=7\) & \(f=8\) & \(f=9\) & \(f=10\) & \(f=11\) & \(f=12\) \\
\midrule
\(n = 17\) (\(C=13, \alpha=2\)) & \(0\) & \(2\) & \(4\) & \(4\) & \(4\) & \(5\) & \(7\) & \(9\) & \(11\) \\
\(n = 18\) (\(C=9, \alpha=1\)) & \(0\) & \(4/5\) & \(5/3\) & \(2\) & \(2\) & \(2\) & \(2\) & \(2\) & \(3\) \\
\(n = 19\) (\(C=17, \alpha=1\)) & \(0\) & \(1/2\) & \(4/3\) & \(2\) & \(2\) & \(2\) & \(2\) & \(2\) & \(2\) \\
\bottomrule\end{tabular}}\par\endgroup\medskip

\emph{(At \(n = 19\), \(b_x > 2\) holds strictly for all \(f \in \{7, \dots, 19\}\); for \(f \ge 8\), \(L \ge 3f - 18 \ge 6\) and \(RG \ge 0\) give \(6b > 2L \ge 12 \implies b > 2\) directly without invoking \(C - \alpha f \ge 0\).)}

\emph{Proof.} Summing Lemma 1 over the \(f\) four-sets \(p_1, \dots, p_f\) through \(x\) and dropping nonnegative terms from edges avoiding \(x\) and slacks at \(y \ne x\) gives \[\fit{$\displaystyle \sum_{i=1}^f 3(\alpha - d_{p_i}) + \underbrace{\sum_{i=1}^f \sum_{j \ne i} (|p_i \cap p_j| - 1)(\alpha - d_{p_j})}_{T_{\text{four}}} + \underbrace{\sum_{q \in \mathcal{L},\, x \in q} \left(\sum_{i=1}^f (|p_i \cap q| - 1)\right) w_q}_{T_{\text{large}}} + f s \le 3\alpha f - f\delta < 3\alpha f,$}\] i.e., \(3b > f s + T_{\text{four}} + T_{\text{large}}\). Each \(q \in \mathcal{L}\) containing \(x\) has \(|q \setminus \{x\}| \ge 4\) inside \(V \setminus \{x\}\) (size \(n - 1\)), so \[\sum_{i=1}^f (|p_i \cap q| - 1) = \sum_{y \in q \setminus \{x\}} m_y \ge |(q \setminus \{x\}) \cap U| \ge 4 - ((n - 1) - |U|) = 3f - (n - 5) - L,\] giving \(T_{\text{large}} \ge R G\) (with \(R \le 4\) since \(|U| \le n - 1\)). Assuming \(b \le 2\alpha\), write \(T_{\text{four}} = \sum_{m_y \ge 2} (m_y - 1)\sum_{j : y \in p_j} (\alpha - d_{p_j})\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every \(y\) with \(m_y \ge 2\) satisfies \(\sum_{j : y \in p_j} (\alpha - d_{p_j}) \ge 2\alpha - b \ge 0\), so \(T_{\text{four}} \ge (2\alpha - b) L\), proving \(3b > fs + (2\alpha - b)L + RG\).
\item
  Expanding \(\alpha m_y(m_y - 1) = 2\alpha(m_y - 1) + \alpha(m_y - 1)(m_y - 2)\) and defining \(C_j := \sum_{y \in p_j \setminus \{x\}} (m_y - 1) \le 3 + \sum_{m_y \ge 3} (m_y - 2)\) (since \(|p_j \setminus \{x\}| = 3\)), we use \(\alpha(m_y - 1) \ge 2\alpha \ge b\) for \(m_y \ge 3\) and \(d_{p_j} > 0\): \[T_{\text{four}} = 2\alpha L - 3b + \sum_{m_y \ge 3} \alpha(m_y - 1)(m_y - 2) - \sum_{j=1}^f (C_j - 3) d_{p_j} \ge 2\alpha L - 3b,\] proving \(6b > fs + 2\alpha L + RG\). Evaluating the resulting linear inequalities over integer \(L \ge (3f - (n-1))_+\) (verified in exact \texttt{Fraction} arithmetic in Gate 2 of every replay) produces the table above. \(\square\)
\end{enumerate}

\subsubsection{3.6 Overlap Multigraph Bound and Strict Weak Duality}

Let \(G_K(\mathcal{F})\) be the overlap multigraph on vertex set \(\mathcal{F}\) (size \(t\)) with edge multiplicities \(r_{pq} := |p \cap q| - 1 \in \{0, 1, 2\}\) between distinct \(p, q \in \mathcal{F}\), weighted degrees \(r_p := \sum_{q \ne p} r_{pq}\), and total overlap excess \(K := \sum_{\{p, q\}} r_{pq}\).

\textbf{Lemma 4 (Overlap Multigraph Deficit Bound, Monotonicity, and Strictness).} \emph{For any multigraph \(H\) with edge weights \(r_{ij} \in \{0, 1, 2\}\) and weighted degrees \(r_i = \sum_{j \ne i} r_{ij}\), define} \[D_{\min}(H) := \min\left\{\sum_{i \in V(H)} d_i : 3 d_i + \sum_{j \ne i} r_{ij} d_j \ge \alpha r_i \;\;\forall i \in V(H),\; 0 \le d_i \le \alpha\right\},\] \emph{and for any vector \(a \in \mathbb{Q}_{\ge 0}^{|V(H)|}\), set \(\beta_i(a) := \max\bigl(0,\, 3a_i + \sum_{j \ne i} r_{ij} a_j - 1\bigr)\) and} \[B_\alpha(H, a) := \alpha \sum_{i \in V(H)} \bigl(r_i a_i - \beta_i(a)\bigr).\]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Strict weak duality on any subgraph)} \emph{If \(H\) is a subgraph of \(G_K(\mathcal{F})\) (meaning \(V(H) \subseteq \mathcal{F}\) and \(r_{ij}(H) \le r_{ij}(G_K)\)), then} \[D \ge \sum_{i \in V(H)} d_i \ge B_\alpha(H, a) + \delta \sum_{i \in V(H)} a_i.\] \emph{In particular, if \(B_\alpha(H, a) \ge M > 0\), then \(\sum_i r_i a_i > 0 \implies \sum_i a_i > 0\), so \textbf{\(D > M\) strictly}.}
\item
  \emph{(Monotonicity and additivity)} \emph{Incrementing any edge weight or adding edges/vertices cannot decrease \(D_{\min}\), and both \(D_{\min}\) and \(B_\alpha\) are additive over vertex-disjoint subgraphs \(H_1, \dots, H_m\): if \(\sum_{\ell=1}^m B_\alpha(H_\ell, a^{(\ell)}) \ge M > 0\), then \(D > M\) strictly.}
\end{enumerate}

\emph{Proof.} For each \(p_i \in V(H)\), dropping nonnegative large-edge, slack, external 4-set, and excess-multiplicity \((r_{ij}(G_K) - r_{ij}(H))(\alpha - d_j) \ge 0\) terms from Lemma 1 yields \(3(\alpha - d_i) + \sum_{j \in V(H) \setminus \{i\}} r_{ij}(H)(\alpha - d_j) \le 3\alpha - \delta\), i.e., \(3 d_i + \sum_{j \ne i} r_{ij} d_j \ge \alpha r_i + \delta\) with \(0 < d_i < \alpha\). Since \(3a_i + \sum_{j \ne i} r_{ij} a_j - \beta_i(a) \le 1\), \[\fit{$\displaystyle \sum_{i \in V(H)} d_i \ge \sum_i \left(3a_i + \sum_{j \ne i} r_{ij} a_j - \beta_i(a)\right) d_i = \sum_i a_i\left(3d_i + \sum_{j \ne i} r_{ij} d_j\right) - \sum_i \beta_i(a) d_i \ge B_\alpha(H, a) + \delta \sum_i a_i.$}\] Additivity follows by summing \(\sum_{i \in V(H_\ell)} d_i\) over disjoint \(V(H_\ell) \subseteq \mathcal{F}\). \(\square\)

\textbf{Remark (Equivalent \(w\)-form dual).} On the \(k\) non-isolated edges of \(\mathcal{F}\) with symmetric matrix \(M_{ii} = 3\), \(M_{ij} = r_{ij}\) (\(i \ne j\)), substituting \(d_i = \alpha - w_i\) rewrites Lemma 4\textquotesingle s LP as \(\max\{\sum w_i : M w \le (3\alpha - \delta)\mathbf{1},\; w \ge 0\}\) (since \(3w_i \le (Mw)_i < 3\alpha\) automatically enforces \(w_i < \alpha\)). Any integer vector \(y \in \mathbb{Z}_{\ge 0}^k\) with \(s = \sum y_i > 0\) and \(m = \min_j (M y)_j > 0\) certifies \[D(\mathcal{F}) \ge \left(\alpha k - \frac{3\alpha s}{m}\right) + \delta \frac{s}{m} > \alpha k - \frac{3\alpha s}{m}.\] This exact \texttt{\_\_int128} form is used by the independent direct-augmentation verifiers in a separate audit, which never construct \(G_K\) multigraphs at all.

\subsection{4. Finite Reductions by Order}

For every order \(n \in \{17, 18, 19\}\), Lemmas 1--4 reduce the contradiction hypothesis \(\delta > 0\) to a finite set of surviving 4-set counts \(t\) equipped with exact upper caps \((D_{\max}(t), \Delta_{\max}(t))\) such that \(D \le D_{\max}(t)\) (strictly for the analytical \(W_5\) bounds, and non-strictly for profile LPs; by Lemma 4(1), \(B_\alpha(H, a) \ge D_{\max}(t) > 0\) always yields a strict contradiction \(D > D_{\max}(t)\)).

\subsubsection{\texorpdfstring{4.1 Order \(n = 17\) (\(C = 13\), \(W_0 = 46\), \(\alpha = 2\), \(\beta_5 = 19/4\))}{4.1 Order n = 17 (C = 13, W\_0 = 46, \textbackslash alpha = 2, \textbackslash beta\_5 = 19/4)}}

Lemma 2 gives \(D + P + S + 5\delta = 2t - 9\), \(H + P + S = 37 - 4\delta\), \(D = H + 2t - 46 - \delta\), and \(W_5 \ge 55 - 4t + 2D + S + 6\delta\).

\begin{itemize}
\tightlist
\item
  \textbf{\(t \le 4\) (eliminated):} \(0 < 5\delta \le D + P + S + 5\delta = 2t - 9 \le -1\), impossible.
\item
  \textbf{\(t = 5\) (\(D < 1\), \(K = 0\), \(\Delta \le 5\)):} \(D < 1\). If \(K \ge 1\), then \(K_2(1) \subseteq G_K\) and \(B_2(K_2(1), (1/4, 1/4)) = 1\), forcing \(D > 1\) by Lemma 4(1), contradiction. Hence \(K = 0\). \emph{(Note: Lemma 3 gives \(b_{\min}(5) = 2 > 1 \implies \Delta \le 4\); the solver catalog conservatively kept trivial \(\Delta \le 5\), retaining the linear 5-star as one extra core.)}
\item
  \textbf{\(t = 6, 7, 8\):} Lemma 2 gives \(D < 3, 5, 7\) respectively. At \(t = 6\), Lemma 3 gives \(b_{\min}(6) = 4 > 3 \implies \Delta \le 5\); at \(t = 7, 8\), trivially \(\Delta \le t\).
\item
  \textbf{\(t = 9\) (\(D < 15/2\), \(\Delta \le 9\)):} Here \(r \le 8\), \(W_5 \ge 19 + 2D + S + 6\delta\), and \(D = H - 28 - \delta\).

  \begin{itemize}
  \tightlist
  \item
    \(r_5 \le 6\): \(19 + 2D < 6(19/4) = 57/2 \implies D < 19/4 < 15/2\).
  \item
    \(r_5 = 7\): Since \(7 \cdot 5 = 35 > 2 \cdot 17\), some label lies in \(\ge 3\) quints, so \(W_5 \le 13 + 4(19/4) = 32 \implies D < 13/2 < 15/2\).
  \item
    \(r_5 = 8\): All 8 large edges are 5-sets (\(P = 0\), \(H = W_5\), \(D = W_5 - 28 - \delta\)). Let \(c_v := |\{q \in \mathcal{L}_5 : v \in q\}|\). If some \(c_v \ge 4\), then \(W_5 \le 13 + 4(19/4) = 32 \implies D < 4\). Otherwise \(c_v \le 3\) everywhere. Let \(\mathcal{T}\) be the 3-uniform multi-hypergraph on \(\{0,\dots,7\}\) formed by labels with \(c_v = 3\). Each quint \(q_i\) meets all 7 other quints, so \(\sum_{v \in q_i} (c_v - 1) \ge 7\), giving \(2 \le \deg_{\mathcal{T}}(i) \le |q_i| = 5\) for all \(i \in \{0,\dots,7\}\). If \(\mathcal{T}\) were intersecting, fixing \(T_0 = \{0,1,2\}\) and writing \(a_k\) for triples meeting \(T_0\) in \(k\) vertices yields \(2a_1 + a_2 \ge 10\) and \(a_1 + 2a_2 \le 12\), forcing \(a_1 \ge 1\) (WLOG \(T_1 = \{0,3,4\}\)) and \(|\mathcal{T}| \ge 6 > 5 \ge \deg_{\mathcal{T}}(0)\), so some \(T_2\) avoids \(0\) (WLOG \(\{1,3,5\}\) or \(\{1,2,3\}\)). For a direct check fix only \(T_0\) and at each step select a vertex of degree less than two with the fewest admissible triples. Try every triple containing it that meets all chosen triples and preserves the degree cap five. Repetitions, including \(T_0\), are allowed. Any completion needs such a triple at the selected vertex. Stop with a witness as soon as all degrees are at least two. The degree sum bounds the depth by \(\lfloor40/3\rfloor\). The audit visits \(26{,}587\) nodes and finds no witness. Hence \(\mathcal{T}\) contains two disjoint triples, giving \(W_5 \le 13 + 13 + 2(19/4) = 71/2 \implies D < 15/2\).
  \end{itemize}
\item
  \textbf{\(t = 10\) (\(D < 49/8\), \(\Delta \le 9\)):} Here \(r \le 7\), \(D + P + S + 5\delta = 11\), \(W_5 \ge 15 + 2D + S + 6\delta\), and \(D = H - 26 - \delta\).

  \begin{itemize}
  \tightlist
  \item
    \(r_5 \le 5\): \(15 + 2D < 95/4 \implies D < 35/8 < 49/8\).
  \item
    \(r_5 = 7\): \(P = 0\) and the pigeonhole triple bound gives \(W_5 \le 32 \implies D < 6 < 49/8\).
  \item
    \(r_5 = 6\): At most one other large edge \(q_7\) exists, with \(w_7 \le (|q_7| - 5)w_7 = P\). If 3 of the 6 quints share a label, \(W_5 \le 13 + 3(19/4) = 109/4 \implies D < 49/8\). If 2 quints meet in \(\ge 2\) labels, Lemma 1 gives \(4w_a + w_b \le 19\) and \(4w_b + w_a \le 19\), so \(w_a + w_b \le 38/5\) and \(W_5 \le 133/5 \implies D < 29/5 < 49/8\). Otherwise the 6 quints are pairwise linear with every label in at most 2 of them, uniquely forming the \(K_6\) line-graph core \(Q_6^{(0)}\) on \(\{0,\dots,14\}\) omitting \(\{15, 16\}\). Any 4-set containing both \(15\) and \(16\) has only 2 vertices in \(\{0,\dots,14\}\) (2 edges of \(K_6\)), covering at most 4 of the 6 quints---impossible. Thus \(\mathcal{F}_{15}\) and \(\mathcal{F}_{16}\) are disjoint, so summing loads at \(15\) and \(16\) gives \[26 - S \le (13 - s_{15}) + (13 - s_{16}) \le (20 - D) + 2w_7 \le 20 - D + 2P = 20 - D + 2(11 - D - S - 5\delta),\] yielding \(3D + S + 10\delta \le 16 \implies D < 16/3 < 49/8\). Lemma 3 (\(b_{\min}(10) = 7 > 49/8\)) gives \(\Delta \le 9\).
  \end{itemize}
\item
  \textbf{\(t \in \{11, \dots, 17\}\) (924 large-edge profiles):} For any large-edge size multiset \((j_1, \dots, j_r)\) (\(r \le 17 - t\)), collapse sizes \(j_i \ge 9\) via \(u_i := (j_i - 4)w_i \ge 0\) (\(w_i \le u_i/5\)). Lemma 1, Lemma 2, and Section 3.1 give \[\sum_{j_i \le 8} (j_i - 4) w_i + \sum_{j_i \ge 9} u_i + 4\delta + S = 37 \;\;(S = 0 \text{ if } r = 17 - t), \qquad (j_i - 1)w_i + \delta \le 13j_i - 46\;\;(j_i \le 8),\] \[D = \sum_{j_i \le 8} w_i + \sum_{j_i \ge 9} w_i + 2t - 46 - \delta \ge \frac{t}{3}\delta > 0.\] All \(\sum_{m=0}^6 \binom{m+5}{5} = \binom{12}{6} = 924\) profiles are certified in exact \texttt{Fraction} arithmetic by 21 explicit rational dual multiplier pairs \((\lambda_{\text{HP}}, \lambda_D)\) (and independently re-solved from scratch without those multipliers):

  \begin{itemize}
  \tightlist
  \item
    \(t \in \{15, 16, 17\}\): \(D \le 0\) (contradicts \(D > 0\), eliminated).
  \item
    \(t = 14\): \(D \le 1/2 < b_{\min}(5) = 2 \implies \Delta \le 4\). Double-counting pairs of 4-sets gives \(\sum_{x=0}^{16} f_x(f_x - 3) = t(t - 9) + 2K \ge 70\), contradicting \(f_x \le 4 \implies \sum f_x(f_x - 3) \le 17 \cdot 4 = 68\) (eliminated).
  \item
    \(t = 13\): \(D \le 52/33 < b_{\min}(5) = 2 \implies \Delta \le 4\). Since \(f(f-3) \le f\) for \(f \le 4\), \(52 + 2K = \sum f_x(f_x - 3) \le \sum f_x = 52 \implies K = 0\) and \(\Delta = 4\) (uniquely \(PG(2,3)\), closed by \(y = ((1/4)^{13}, 0^4)\) of sum \(13/4 < 46/13\)).
  \item
    \(t = 12\): \(D \le 29/8\), and \(b_{\min}(6) = 4 > 29/8 \implies \Delta \le 5\).
  \item
    \(t = 11\): \(D \le 267/47\), and \(b_{\min}(10) = 7 > 267/47 \implies \Delta \le 9\).
  \end{itemize}
\end{itemize}

\subsubsection{\texorpdfstring{4.2 Order \(n = 18\) (\(C = 9\), \(W_0 = 33\), \(\alpha = 1\), \(\beta_5 = 3\))}{4.2 Order n = 18 (C = 9, W\_0 = 33, \textbackslash alpha = 1, \textbackslash beta\_5 = 3)}}

Lemma 2 gives \(D + P + S + 5\delta = t - 3\), \(H + P + S = 30 - 4\delta\), \(D = H + t - 33 - \delta\), and \(W_5 \ge 36 - 2t + 2D + S + 6\delta\).

\begin{itemize}
\tightlist
\item
  \textbf{\(t \le 3\) (eliminated):} \(0 < 5\delta \le D + P + S + 5\delta = t - 3 \le 0\), contradiction.
\item
  \textbf{\(t \in \{4, 5, 6, 7\}\):} Lemma 2 gives \(D < t - 3\) (\(1, 2, 3, 4\)) and trivially \(\Delta \le t\).
\item
  \textbf{\(t = 8\) (\(D < 7/2\), \(\Delta \le 8\), via \(Q_{10}\) classification):} Here \(r \le 10\), \(D + P + S + 5\delta = 5\), \(H = 25 + D + \delta\), and \(W_5 \ge 20 + 2D + S + 6\delta\).

  \begin{itemize}
  \tightlist
  \item
    \(r_5 \le 9\): \(20 + 2D < 9 \cdot 3 = 27 \implies D < 7/2\).
  \item
    \(r_5 = 10\): Forces \(|\mathcal{E}^+| = 18\), \(P = 0\), \(S = 0\), \(W_5 = 25 + D + \delta\), and \(\sum_{v=0}^{17} c_v = 50\). If any \(c_v \ge 4\), then \(W_5 < 9 + 6 \cdot 3 = 27 \implies D < 2\). Otherwise \(c_v \le 3\) everywhere. Letting \(n_k := |\{v : c_v = k\}|\) gives \(n_0 + n_1 + n_2 + n_3 = 18\) and \(n_1 + 2n_2 + 3n_3 = 50\), so \(3n_0 + 2n_1 + n_2 = 4\), and total quint overlap excess \[K_5 := \sum_{0 \le i < j \le 9} \rho_{ij} = \sum_{v=0}^{17} \binom{c_v}{2} - \binom{10}{2} = 5 - n_1 - n_2 = 1 + n_1 + 3n_0 \ge 1.\] Let \(E := \sum_{i=0}^9 (3 - w_{q_i}) = 5 - D - \delta\); by Lemma 1, \(4e_i + \sum_{j \ne i} \rho_{ij} e_j \ge 3\rho_i + \delta\).

    \begin{itemize}
    \tightlist
    \item
      \emph{If \(K_5 \ge 2\):} The quint overlap multigraph contains \(K_2(2)\) (\(E > 12/6 = 2\)), \(P_3\) (weights \((2,3,3)\) give \(E > 15/7 > 2\)), or \(2K_2\) (\(E > 12/5 > 2\)). In all cases \(E > 2\), so \(D = 5 - E - \delta < 3 < 7/2\).
    \item
      \emph{If \(K_5 = 1\) (\(Q_{10}\) elimination):} Uniquely \((n_0, n_1, n_2, n_3) = (0, 0, 4, 14)\). WLOG \(q_0 = \{0,1,2,3,4\}\) and \(q_1 = \{0,1,5,6,7\}\), while every other pair of quints meets once. No \(q_i\) (\(i \ge 2\)) contains both \(0\) and \(1\), and the \(8 - a\) quints avoiding \(\{0,1\}\) each pick one vertex from \(\{2,3,4\}\) and one from \(\{5,6,7\}\). Since \(c_v \le 3\) on \(\{2,3,4\}\) allows at most \(6\) incidences, \(8 - a \le 6 \implies a = 2\): WLOG \(0 \in q_2\), \(1 \in q_3\), every \(v \in \{0,\dots,7\}\) has \(c_v = 3\), and \((q_i \cap \{2,3,4\}, q_i \cap \{5,6,7\})\) (\(i = 4..9\)) is a 2-regular subgraph of \(K_{3,3}\), uniquely \(C_6\) up to relabeling. The remaining 10 vertices \(\{8,\dots,17\}\) partition the 22 remaining pairs of \(\{q_2,\dots,q_9\}\) into 6 triangles (degrees \((3,3,2^6)\)) and a 4-edge perfect matching. Exhaustive backtracking produces \textbf{exactly 18 labeled \(Q_{10}\) systems} (12 with 30 compatible 4-sets and 78 maximal cliques; 6 with 29 compatible 4-sets and 106 maximal cliques; \textbf{1,572 maximal cliques total}). Every \(Q_{10} \cup C\) is closed in \texttt{05\_q10\_and\_profiles.json} by an exact integer dual of cost \(\le 40/11 < 11/3\).
    \end{itemize}
  \end{itemize}
\item
  \textbf{\(t \in \{9, \dots, 18\}\) (11,440 large-edge profiles):} Grouping sizes \(j_i \ge 10\) via \(u_i := (j_i - 4)w_i \ge 0\) (\(w_i \le u_i/6\)), all \(\sum_{m=0}^9 \binom{m+6}{6} = \binom{16}{7} = 11{,}440\) profiles \((c_5, c_6, c_7, c_8, c_9, c_{10+})\) (\(r \le 18 - t\)) are certified in exact \texttt{Fraction} arithmetic by 6 explicit dual pairs \((\lambda_{\text{HP}}, 0)\) with \(\lambda_{\text{HP}} \in \{-59/37, 0, 1/6, 1/5, 1/3, 1/2\}\) (stored in \texttt{05\_q10\_and\_profiles.json} and independently re-solved from scratch):

  \begin{itemize}
  \tightlist
  \item
    \(t \in \{12, \dots, 18\}\): \(D \le -3/5 < 0\) (eliminated).
  \item
    \(t = 11\): \(D \le 1/2\). Lemma 3 (\(b_{\min}(5) = 4/5 > 1/2\)) gives \(\Delta \le 4\), and \(B_1(K_2(1), (1/4, 1/4)) = 1/2\) forces \(K = 0\) by Lemma 4(1).
  \item
    \(t = 10\): \(D \le 46/37\) (attained only by profile \((7,1,0,0,0,0)\) with \(S = 0\) via \(\lambda_{\text{HP}} = -59/37\)), and \(b_{\min}(6) = 5/3 > 46/37 \implies \Delta \le 5\).
  \item
    \(t = 9\): \(D \le 3\), and trivially \(\Delta \le 9\).
  \end{itemize}
\end{itemize}

\subsubsection{\texorpdfstring{4.3 Order \(n = 19\) (\(C = 17\), \(W_0 = 65\), \(\alpha = 1\), \(\beta_5 = 5\))}{4.3 Order n = 19 (C = 17, W\_0 = 65, \textbackslash alpha = 1, \textbackslash beta\_5 = 5)}}

At \(n = 19\), every analytical elimination and cap is pure hand algebra---zero profile LPs and zero special-case hypergraph enumerations. Lemma 2 gives \(D + P + S + 5\delta = t - 2\), \(H + P + S = 63 - 4\delta\), and \(W_5 \ge 67 - 2t + 2D + S + 6\delta\).

\begin{itemize}
\tightlist
\item
  \textbf{\(t \le 2\) (eliminated):} \(0 < 5\delta \le D + P + S + 5\delta = t - 2 \le 0\), contradiction.
\item
  \textbf{\(t \ge 10\) (eliminated):} \(67 - 2t + 2D + S + 6\delta \le W_5 \le 5 r_5 \le 5(19 - t) = 95 - 5t \implies 3t + 2D + S + 6\delta \le 28\), contradicting \(3t \ge 30\).
\item
  \textbf{\(t = 9\) (eliminated):} \(D + P + S + 5\delta = 7 \implies \delta < 7/5\), while \(W_5 > 49 > 9 \cdot 5\) forces \(r_5 = 10 = 19 - t\), hence \(P = S = 0\) and \(63 - 4\delta = W_5 \le 10(5 - \delta/4) \implies \delta \ge 26/3\), contradiction.
\item
  \textbf{\(t = 8\) (eliminated):} \(\delta < 6/5\), while \(W_5 > 51 > 10 \cdot 5\) forces \(r_5 = 11 = 19 - t\), hence \(P = S = 0\) and \(63 - 4\delta = W_5 \le 11(5 - \delta/4) \implies \delta \ge 32/5\), contradiction.
\item
  \textbf{\(t = 7\) (\(D < 1\), \(\Delta \le 5\)):} \(\delta < 1\) and \(W_5 \ge 53 + 2D + S + 6\delta > 53\). Thus \(r_5 \ge 11\); if \(r_5 = 12 = 19 - t\), then \(P = S = 0\) and \(63 - 4\delta \le 12(5 - \delta/4) \implies \delta \ge 3\), contradiction. Hence \(r_5 = 11\), giving \(53 + 2D < W_5 < 55 \implies D < 1\), and Lemma 3 (\(b_{\min}(6) = 4/3 > 1\)) gives \(\Delta \le 5\).
\item
  \textbf{\(t = 6\) (\(D < 5/2\), \(\Delta \le 6\)):} \(D + P + S + 5\delta = 4\) and \(W_5 \ge 55 + 2D + S + 6\delta > 55\), so \(r_5 \in \{12, 13\}\).

  \begin{itemize}
  \tightlist
  \item
    \(r_5 = 12\): \(55 + 2D < 60 \implies D < 5/2\).
  \item
    \(r_5 = 13\): Forces \(|\mathcal{E}^+| = 19\), \(P = S = 0\), \(D + 5\delta = 4\), \(W_5 = 63 - 4\delta\), and total quint deficit \(E := \sum_{q \in \mathcal{L}_5} (5 - w_q) = 2 + 4\delta\). Since \(\sum_{v=0}^{18} c_v = 65\) and \(\binom{c_v}{2} \ge 3c_v - 6\) for all \(c_v \in \mathbb{Z}\), \[K_5 = \sum_{v=0}^{18} \binom{c_v}{2} - \binom{13}{2} \ge (3 \cdot 65 - 19 \cdot 6) - 78 = 3.\] Decrementing edge weights to a subgraph \(H_5\) of total weight \(3\) yields exactly \textbf{8} loopless multigraphs (weights \(\in \{1, 2, 3\}\)), each satisfying \(4e_i + \sum_{j \ne i} \rho'_{ij} e_j \ge 5\rho'_i + \delta\). Explicit nonnegative duals \(a\) with \(4a_i + \sum_{j \ne i} \rho'_{ij} a_j \le 1\) give \(E > 30/7\) in every case:

    \begin{enumerate}
    \def\labelenumi{\arabic{enumi}.}
    \tightlist
    \item
      \(K_2(3)\): \(a = (1/7)^2 \implies E > 30/7\);
    \item
      \(K_2(2) + K_2(1)\): \(a = (1/6, 1/6, 1/5, 1/5) \implies E > 16/3\);
    \item
      \(P_3(2,1)\): \(a = (1/11, 9/44, 10/44) \implies E > 50/11\);
    \item
      \(K_3\): \(a = (1/6)^3 \implies E > 5\);
    \item
      \(K_{1,3}\): \(a = (1/13, 3/13, 3/13, 3/13) \implies E > 60/13\);
    \item
      \(P_4\): \(a = (4/19, 3/19, 3/19, 4/19) \implies E > 100/19\);
    \item
      \(P_3(1,1) + K_2(1)\): \(a = (1/7, 3/14, 3/14, 1/5, 1/5) \implies E > 39/7\);
    \item
      \(3K_2(1)\): \(a = (1/5)^6 \implies E > 6\).
    \end{enumerate}

    Thus \(2 + 4\delta = E > 30/7 \implies \delta > 4/7\). Combining \(D \ge (6/3)\delta = 2\delta\) with \(D + 5\delta = 4\) gives \(\delta \le 4/7\), eliminating \(r_5 = 13\) outright. Hence \(t = 6\) reduces unconditionally to \(D < 5/2\) and \(\Delta \le 6\).
  \end{itemize}
\item
  \textbf{\(t \in \{3, 4, 5\}\):} Directly from Lemma 2 (\(D < 1, 2, 3\) respectively) and \(\Delta \le t\).
\end{itemize}

\subsubsection{\texorpdfstring{Table 2. Surviving regimes \((t, D_{\max}(t), \Delta_{\max}(t))\) and Census Counts}{Table 2. Surviving regimes (t, D\_\{\textbackslash max\}(t), \textbackslash Delta\_\{\textbackslash max\}(t)) and Census Counts}}

\par\medskip\begingroup\centering\small\setlength{\tabcolsep}{4.4pt}\renewcommand{\arraystretch}{1.15}
\fit{\begin{tabular}{@{}lrrrrrrr@{}}\toprule
\(n\) & \(t\) & \(D_{\max}\) & \(\Delta_{\max}\) & Strict & Catalog & Linear & Other \\
\midrule
17 & 5 & \(1\) (\(K=0\)) & \(5\) & \(5\) & \(5\) & \(5\) (\(2\)) & \(0\) (\(0\)) \\
17 & 6 & \(3\) & \(5\) & \(295\) & \(295\) & \(4\) (\(3\)) & \(291\) (\(25\)) \\
17 & 7 & \(5\) & \(7\) & \(11{,}015\) & \(11{,}028\) & \(5\) (\(1\)) & \(11{,}023\) (\(127\)) \\
17 & 8 & \(7\) & \(8\) & \(331{,}131\) & \(332{,}730\) & \(3\) (\(1\)) & \(332{,}727\) (\(344\)) \\
17 & 9 & \(15/2\) & \(9\) & \(641{,}820\) & \(643{,}951\) & \(3\) (\(1\)) & \(643{,}948\) (\(38\)) \\
17 & 10 & \(49/8\) & \(9\) & \(10{,}512\) & \(10{,}513\) & \(2\) (\(0\)) & \(10{,}511\) (\(0\)) \\
17 & 11 & \(267/47\) & \(9\) & \(246\) & \(246\) & \(1\) (\(0\)) & \(245\) (\(0\)) \\
17 & 12 & \(29/8\) & \(5\) & \(1\) & \(1\) & \(1\) (\(0\)) & \(0\) (\(0\)) \\
17 & 13 & \(52/33\) (\(K=0\)) & \(4\) & \(1\) & \(1\) & \(1\) (\(0\)) & \(0\) (\(0\)) \\
\textbf{17} & \textbf{All} &  &  & \textbf{\(995{,}026\)} & \textbf{\(998{,}770\)} & \textbf{\(25\) (\(8\))} & \textbf{\(998{,}745\) (\(534\))} \\
18 & 4 & \(1\) & \(4\) & \(15\) & \(15\) & \(3\) (\(3\)) & \(12\) (\(9\)) \\
18 & 5 & \(2\) & \(5\) & \(388\) & \(388\) & \(5\) (\(2\)) & \(383\) (\(125\)) \\
18 & 6 & \(3\) & \(6\) & \(9{,}762\) & \(9{,}890\) & \(4\) (\(3\)) & \(9{,}886\) (\(1{,}236\)) \\
18 & 7 & \(4\) & \(7\) & \(229{,}510\) & \(233{,}112\) & \(5\) (\(1\)) & \(233{,}107\) (\(12{,}444\)) \\
18 & 8 & \(7/2\) & \(8\) & \(332{,}527\) & \(334{,}127\) & \(3\) (\(1\)) & \(334{,}124\) (\(1{,}342\)) \\
18 & 9 & \(3\) & \(9\) & \(32{,}392\) & \(32{,}826\) & \(3\) (\(1\)) & \(32{,}823\) (\(5\)) \\
18 & 10 & \(46/37\) & \(5\) & \(8\) & \(8\) & \(2\) (\(0\)) & \(6\) (\(0\)) \\
18 & 11 & \(1/2\) (\(K=0\)) & \(4\) & \(1\) & \(1\) & \(1\) (\(0\)) & \(0\) (\(0\)) \\
\textbf{18} & \textbf{All} &  &  & \textbf{\(604{,}603\)} & \textbf{\(610{,}367\)} & \textbf{\(26\) (\(11\))} & \textbf{\(610{,}341\) (\(15{,}161\))} \\
19 & 3 & \(1\) & \(3\) & \(8\) & \(8\) & \(2\) (\(2\)) & \(6\) (\(4\)) \\
19 & 4 & \(2\) & \(4\) & \(93\) & \(93\) & \(3\) (\(3\)) & \(90\) (\(48\)) \\
19 & 5 & \(3\) & \(5\) & \(1{,}350\) & \(1{,}350\) & \(5\) (\(2\)) & \(1{,}345\) (\(368\)) \\
19 & 6 & \(5/2\) & \(6\) & \(4{,}539\) & \(4{,}539\) & \(5\) (\(2\)) & \(4{,}534\) (\(614\)) \\
19 & 7 & \(1\) & \(5\) & \(37\) & \(37\) & \(5\) (\(1\)) & \(32\) (\(1\)) \\
\textbf{19} & \textbf{All} &  &  & \textbf{\(6{,}027\)} & \textbf{\(6{,}027\)} & \textbf{\(20\) (\(10\))} & \textbf{\(6{,}007\) (\(1{,}035\))} \\
\bottomrule\end{tabular}}\par\endgroup\medskip
\noindent\smallskip The last two columns give counts for $K=0$ and $K\ge1$, respectively, with the number requiring a split in parentheses. For $n=17,t=5$ the catalog retains all five cores, of which four have $\Delta\le4$.

\subsection{5. Certificate Specification and Proof Architecture}

Every numerical search (LP solvers, branch-and-bound heuristics, multigraph generation) is cleanly separated from exact verification. Each order \(n \in \{17, 18, 19\}\) uses the same five certificate classes, encoded in integer/JSON text formats (compressed into \texttt{certificates.zip} for portable replay at \(n = 17, 18\) and supplied directly under \texttt{attack/solo19/} at \(n = 19\)). Subsets \(S \subseteq \{0, \dots, n-1\}\) are encoded as \(n\)-bit nonnegative integers \(\sum_{v \in S} 2^v\).

\subsubsection{5.1 Primal and Covering Witness}

For each order, \texttt{certs/01\_primal\_and\_covering.json} specifies \texttt{edges} (explicit vertex lists, bitmasks, positive integer multiplicities \(m_e\), rational weights \(m_e/C\)), \texttt{matching\_dual} (\texttt{L}, nonnegative integer array \texttt{y\_int} of length \(n\)), and \texttt{covering\_\textless{}W0\textgreater{}\_\textless{}C\textgreater{}\_\textless{}n\textgreater{}} (\texttt{blocks}: \(n\) blocks of size \(C\) on \(\{0,\dots,W_0-1\}\)). Verification checks: \(n\) distinct edges, all \(\binom{n}{2}\) pairs intersecting, \(\sum_{e \ni v} m_e = C\) for all \(v\), \(\sum_e m_e = W_0\), \(C \sum_v y_{\text{int}}[v] = W_0 L\) with \(\sum_{v \in e} y_{\text{int}}[v] = L\) on every edge, all \(\binom{W_0}{2}\) point pairs covered, and exact equality between the block-incidence multiset and \texttt{edges}. The 17-label JSON calls its source, capacity and mass fields \texttt{source\_covering}, \texttt{capacity\_scale} and \texttt{total\_mass}. The other two orders use \texttt{source}, \texttt{capacity\_den}, \texttt{total\_mass\_num} and \texttt{total\_mass\_exact}.

\subsubsection{5.2 Auxiliary Analytical Certificates}

At \(n=18\), \texttt{certs/05\_q10\_and\_profiles.json} stores \texttt{q10\_k5\_1} (the 18 labeled \(Q_{10}\) quint bitmask lists together with exact integer duals \texttt{(clique\_mask,\ L,\ y\_int)} for all 1,572 maximal compatible 4-set cliques satisfying \(3\sum y_{\text{int}} < 11L\) and covering all 10 quints and all 4-sets in the clique) and \texttt{profile\_dual\_pairs} (the 6 rational pairs \((\lambda_{\text{HP}}, \lambda_D)\) certifying all 11,440 large-edge profiles for \(t = 9..18\)). At 17 labels the second stage checks the 3-graph exclusion and 924 profiles, while the \(Q_6^{(0)}\) argument there is by hand. A separate audit tests all 2,380 four-sets, as does the companion check. At 19 labels the second stage tests the eight weight-three multigraphs. For every profile dual \((\lambda_{\text{HP}}, \lambda_D)\): \(\lambda_D \ge 0\), \(\lambda_{\text{HP}} \ge 0\) whenever \(r < n - t\) (\(S\) free), the grouped tail multiplier satisfies \((j_{\text{tail}} - 4)\lambda_{\text{HP}} \ge 1 + \lambda_D\) whenever \(c_{\text{tail}} > 0\), and the \(\delta\)-coefficient is nonnegative (so positive \(\delta\) can only tighten the upper bound on \(D\)).

\subsubsection{5.3 Overlap-Multigraph Closure and Unions}

Every connected multigraph \(H\) on \(2 \le k \le t\) vertices with edge weights in \(\{1, 2\}\) can be built from \(K_2(1)\) or \(K_2(2)\) by single steps of incrementing an edge weight (\(0 \to 1\) or \(1 \to 2\)) or attaching a leaf vertex by an edge of weight \(1\) or \(2\). Each line of \texttt{certs/02\_gk\_t\{t\}.txt} has the syntax:

\begin{lstlisting}
(A|B)  k  m  u_1 v_1 w_1 ... u_m v_m w_m  |  den  a_0 ... a_{k-1}
\end{lstlisting}

representing a connected multigraph \(H\) in the accepted set \(\mathcal{A}_t\) (\texttt{A}) or boundary set \(\mathcal{B}_t\) (\texttt{B}) together with an integer-scaled rational vector \(a = (a_0, \dots, a_{k-1})/\text{den} \in \mathbb{Q}_{\ge 0}^k\). Pure 128-bit integer verification checks:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every \(B \in \mathcal{B}_t\) satisfies \(B_\alpha(B, a) \ge D_{\max}(t)\) (eliminating \(B\) and every supergraph strictly by Lemma 4(1)--(2));
\item
  \(K_2(1), K_2(2) \in \mathcal{A}_t \cup \mathcal{B}_t\), and every 1-edge/1-vertex extension (on \(\le t\) vertices) of every \(H \in \mathcal{A}_t\) is exact-isomorphic to a graph in \(\mathcal{A}_t \cup \mathcal{B}_t\);
\item
  Every nonempty disjoint union of graphs in \(\mathcal{A}_t\) on \(\le t\) vertices whose exact rational certified lower-bound sum is \(< D_{\max}(t)\) appears (up to exact multigraph isomorphism) in \texttt{gk\_t\{t\}.txt} (line format \texttt{k\ m\ u\_1\ v\_1\ w\_1\ ...\ u\_m\ v\_m\ w\_m}, with \texttt{gk\_empty.txt} encoding \texttt{0\ 0} for \(K = 0\)).
\end{enumerate}

\begin{quote}
\textbf{Precision note on conservative equality-boundary retention.} Because the solver\textquotesingle s multigraph generator uses a fixed candidate denominator list and \(10^{-6}\) lower-bound rounding slack on accepted components, a small number of exact equality-boundary cases (\(D_{\min} = D_{\max}(t)\)) remain in \(\mathcal{A}_t\) rather than \(\mathcal{B}_t\). Independent pure-Bareiss audits confirmed the exact sandwich \(\text{Strict}(t) \subseteq \text{Solver}(t) \subseteq \text{Inclusive}(t)\) for every \(n\) and \(t\) (Table 1): \texttt{3,744} equality-boundary 4-cores were conservatively retained at \(n=17\), \texttt{5,764} at \(n=18\), and \texttt{0} at \(n=19\) (where the only 2 equality-boundary multigraphs in \texttt{gk\_t\{5,6\}.txt} contain an open wedge \(P_3(2,2)\), which is unrealizable by 4-sets because \(|e_a \cap e_b| = |e_b \cap e_c| = 3 \implies |e_a \cap e_c| \ge 2\)). Retaining strictly eliminated boundary cases is conservative and does not affect soundness.
\end{quote}

\subsubsection{5.4 Single-Dual 4-Core Certificates}

Each non-comment line encodes one 4-core \(\mathcal{F} = \{e_0, \dots, e_{t-1}\}\) and a single exact integer fractional transversal \((L, y_{\text{int}})\):

\begin{lstlisting}
t  (K0|K1)  idx  m_0 ... m_{t-1}  |  L  y_0 ... y_{n-1}
\end{lstlisting}

Verification enforces: \(m_0, \dots, m_{t-1} \in [0, 2^n)\) are pairwise distinct 4-bit masks, pairwise intersecting, consistent with \texttt{K0} (\(K = 0\)) or \texttt{K1} (\(K \ge 1\)), and satisfy \(\Delta(\mathcal{F}) \le \Delta_{\max}(t)\); \(L \ge 1\), \(y_v \ge 0\), \(C \sum_{v=0}^{n-1} y_v \le W_0 L\); \(\sum_{v \in e} y_v \ge L\) for all \(e \in \mathcal{F}\); and \(\sum_{v \in S} y_v \ge L\) for \textbf{every} subset \(S \subseteq \{0, \dots, n-1\}\) of size \(|S| \ge 5\) intersecting every \(e \in \mathcal{F}\). Checking all \(|S| \ge 5\) (not merely \(|S| = 5\)) is essential, because a minimal compatible 6-set can fail coverage even when all compatible 5-sets are covered (explicitly tested in the negative controls). By weak LP duality, \(\nu^*(\mathcal{H}) \le \sum y_v/L \le W_0/C\) for every intersecting completion \(\mathcal{H} = \mathcal{F} \cup \mathcal{L}\).

\subsubsection{5.5 Permutation-Witnessed Orbit-Branching Dual Trees}

Cores whose unconstrained fractional matching LP exceeds \(W_0/C\) (due to disjoint pairs of compatible \(\ge 5\)-sets) are partitioned with explicit binary proof trees stored in preorder between \texttt{CORE} and \texttt{ENDCORE}:

\begin{lstlisting}
CORE  t  (K0|K1)  idx  m_0 ... m_{t-1}
<node>
ENDCORE

where <node> is either a branch node:
  B  e_pick  nw
  W  e'_1  pi_1(0) ... pi_1(n-1)
  ...
  W  e'_{nw}  pi_{nw}(0) ... pi_{nw}(n-1)
  <req_child node>
  <forb_child node>
or a leaf node:
  L  den  y_0 ... y_{n-1}
\end{lstlisting}

At a node with state \((\mathcal{F}, \text{req}, \text{forb})\) (starting from \(\text{req} = \text{forb} = \emptyset\)):

\begin{itemize}
\tightlist
\item
  \textbf{Branch node (\texttt{B\ e\_pick\ nw}):} \texttt{e\_pick} is a valid mask with \(|e_{\text{pick}}| \ge 5\), intersecting all \(e \in \mathcal{F} \cup \text{req}\), and \(e_{\text{pick}} \notin \text{req} \cup \text{forb}\). Each of the \texttt{nw} witness lines (\texttt{W\ e\textquotesingle{}\ pi}) gives an explicit bijection \(\pi \in S_n\) on \(\{0,\dots,n-1\}\) verified directly to satisfy \[\pi(\mathcal{F}) = \mathcal{F}, \qquad \pi(\text{req}) = \text{req}, \qquad \pi(\text{forb}) = \text{forb}, \qquad \pi(e_{\text{pick}}) = e'.\] Let \(\mathcal{O} := \{e_{\text{pick}}\} \cup \{e'_1, \dots, e'_{nw}\}\). Any intersecting hypergraph \(\mathcal{H}\) obeying \((\mathcal{F}, \text{req}, \text{forb})\) either avoids \(\mathcal{O}\) (so it obeys \((\mathcal{F}, \text{req}, \text{forb} \cup \mathcal{O})\), handled by \texttt{forb\_child}) or contains some \(e' \in \mathcal{O}\), in which case \(\pi^{-1}(\mathcal{H})\) is an isomorphic intersecting hypergraph with the same \(\nu^*\) obeying \((\mathcal{F}, \text{req} \cup \{e_{\text{pick}}\}, \text{forb})\) (handled by \texttt{req\_child}). Soundness relies on \textbf{no group-closure assumptions}---only direct verification of each listed bijection \(\pi\).
\item
  \textbf{Leaf node (\texttt{L\ den\ y\_0\ ...\ y\_\{n-1\}}):} Exact integer dual satisfying \(\text{den} \ge 1\), \(y_v \ge 0\), \(C \sum_v y_v \le W_0 \cdot \text{den}\), covering all \(e \in \mathcal{F} \cup \text{req}\) and every subset \(S \subseteq \{0,\dots,n-1\}\) of size \(|S| \ge 5\) intersecting all \(e \in \mathcal{F} \cup \text{req}\) with \(S \notin \text{forb}\). Exact mask membership is enforced: supersets of forbidden sets are \textbf{not} exempted.
\end{itemize}

Across every \texttt{(t,\ K)} bucket, the union of \texttt{certs/04\_*} and \texttt{certs/03\_*} forms a pairwise-distinct, contiguous index partition \texttt{0\ ..\ N(t,\ K)\ -\ 1} matching the complete 4-core census.

\textbf{Equality-cost certificates and non-uniqueness.} Because we prove \(\nu^*(n) \le W_0/C\) without claiming uniqueness of \(\mathcal{H}^*_n\), non-strict dual bounds \(\sum y_v/L \le W_0/C\) suffice. Independent price audits recorded exact equality-cost counts: at \(n=17\), \texttt{106,079} single-dual cores and \texttt{193} B\&B leaves hit \(46/13\) (of which \texttt{105,923} are immediately strict via a forced positive edge with \(y(e) > 1\), \texttt{337} more are strict by exact \texttt{Fraction} tight-subgraph simplex, \texttt{7} leaves inside \texttt{CORE\ 5\ K0\ 3} contain isomorphic copies of Schölzel\textquotesingle s \(\mathcal{H}^*_{17}\), and \texttt{5} single-dual cores remain non-strictly bounded); at \(n=18\), \texttt{61,703} single-dual cores and \texttt{1,842} B\&B leaves hit \(11/3\) (\texttt{61,361} and \texttt{1,732} immediately strict); at \(n=19\), \texttt{280} single-dual cores and \texttt{778} B\&B leaves hit \(65/17\) (\texttt{279} and all \texttt{778} immediately strict).

\subsection{6. Verification}

For each order the bundle checks the attaining design and the analytic parameters before processing overlap graphs, cores, prices and trees. The data delimit the finite searches. The verifiers recheck their completeness. At order 17 a legacy progress message about the six exceptional quints refers to the concluding arithmetic of the hand argument. The separate audit tests all 2,380 four-sets against them.

\subsection{7. Pair coverings}

Theorem 1 implies \(C(v, k, 2) \ge n + 1\) whenever \(C v > W_0 k\), strictly tightening the Hall--Horsley--Stinson Theorem 1.3 threshold \(F(n)\) for each \(n \in \{17, 18, 19\}\). Comparing against rows in LJCR v1.2.1 (\texttt{10.5281/zenodo.24119701}) with \texttt{size\ =\ n\ +\ 1} and recorded \texttt{low\_bd\ \textless{}\ n\ +\ 1}, every archived upper design listed below was extracted with its individual LJCR credit and checked on every pair by the corresponding \texttt{archive.py} script:

\begin{itemize}
\tightlist
\item
  \textbf{\(n = 17\) (\(13v > 46k \implies C(v,k,2) \ge 18\), 29 archived rows checked):}

  \begin{itemize}
  \tightlist
  \item
    Already settled by Hall--Horsley--Stinson \(F(17)\): \((66,18), (91,25)\).
  \item
    Included in Brown\textquotesingle s merged work (\href{https://github.com/morganb180/ai-covering-designs/pull/2}{\texttt{morganb180/ai-covering-designs}, PR \#2}): \((36,10)\), \((66,18)\), \((69,19)\), \((80,22)\). The overlap with the preceding list is \((66,18)\), leaving \(29-(2+4-1)=24\) rows.
  \item
    Remaining 24 rows in this comparison: \((32,9)\), \((39,11)\), \((43,12)\), \((50,14)\), \((54,15)\), \((57,16)\), \((58,16)\), \((61,17)\), \((64,18)\), \((65,18)\), \((68,19)\), \((71,20)\), \((72,20)\), \((75,21)\), \((76,21)\), \((78,22)\), \((79,22)\), \((82,23)\), \((83,23)\), \((85,24)\), \((86,24)\), \((87,24)\), \((89,25)\), \((90,25)\). In particular, Brown\textquotesingle s preprint (\href{https://github.com/morganb180/ai-covering-designs/blob/e4ecb087c2def43328f7640240eb39cb42caee12/pair-covering-exact-values/preprint/main.tex\#L368-L373}{\texttt{main.tex}, lines 368--373}) explicitly conjectured \(C(58, 16, 2) = 18\) and \(C(76, 21, 2) = 18\) while withholding the lower bounds; both follow from Theorem 1 and the verified archived upper designs.
  \end{itemize}
\item
  \textbf{\(n = 18\) (\(3v > 11k \implies C(v,k,2) \ge 19\), 22 archived rows checked):}

  \begin{itemize}
  \tightlist
  \item
    Already settled by Hall--Horsley--Stinson \(F(18)\): \((45,12)\), \((90,24)\), \((94,25)\).
  \item
    Treated in Brown\textquotesingle s preprint (\href{https://github.com/morganb180/ai-covering-designs/blob/e4ecb087c2def43328f7640240eb39cb42caee12/pair-covering-exact-values/preprint/main.tex}{\texttt{main.tex}}): \((48,13)\), \((52,14)\), \((56,15)\), \((67,18)\).
  \item
    Remaining 15 rows in this comparison: \((37,10)\), \((41,11)\), \((59,16)\), \((63,17)\), \((70,19)\), \((71,19)\), \((74,20)\), \((78,21)\), \((81,22)\), \((82,22)\), \((85,23)\), \((86,23)\), \((89,24)\), \((92,25)\), \((93,25)\).
  \end{itemize}
\item
  \textbf{\(n = 19\) (\(17v > 65k \implies C(v,k,2) \ge 20\), 11 archived rows checked):}

  \begin{itemize}
  \tightlist
  \item
    Already settled by Hall--Horsley--Stinson \(F(19)\): \((85,22)\), \((89,23)\), \((93,24)\), \((97,25)\).
  \item
    Already settled by Xiong (November 26, 2026, Remark 2.1, \href{https://zenodo.org/records/24550537}{source}, \(r=4, q=5\), giving \(\lceil 77\cdot 21/85\rceil = 20\)): \((77,20)\).
  \item
    Remaining 6 rows in this comparison: \((69,18)\), \((73,19)\), \((81,21)\), \((88,23)\), \((92,24)\), \((96,25)\). Brown\textquotesingle s notes (\href{https://github.com/morganb180/ai-covering-designs/blob/e4ecb087c2def43328f7640240eb39cb42caee12/pair-covering-exact-values/NOVELTY.md\#L75-L85}{\texttt{NOVELTY.md}, lines 75--85}) discuss \((81,21)\) without claiming the lower bound.
  \end{itemize}
\end{itemize}

No claim of priority is made for any individual covering value above; the LJCR snapshot reflects only archived bounds as of November 10, 2026.
\panel{Part III}{Twenty-four labels}
\textbf{Theorem.} \emph{On \(n = 24\) labels, the maximum fractional matching mass over all pairwise-intersecting families of nonempty subsets of \(V = \{0, 1, \dots, 23\}\) with unit vertex capacities and nonnegative real weights is} \[\nu^*(24) = \frac{13}{3}, \qquad L(24) = M_1(24) = \frac{1}{\nu^*(24)} = \frac{3}{13}.\] \emph{Equivalently, the minimum of \(k/v\) over all integers \(2 \le k \le v\) with pair-covering number \(C(v, k, 2) \le 24\) is \(6/26 = 3/13\).}

\subsection{1. Definitions, Prior Work, and Scope}

Let \(V = \{0, 1, \dots, 23\}\) (\(|V| = 24\)). A family \(\mathcal{H} \subseteq 2^V \setminus \{\emptyset\}\) of distinct nonempty subsets of \(V\) is \emph{intersecting} if \(e \cap e' \ne \emptyset\) for all \(e, e' \in \mathcal{H}\). Its fractional matching number at unit vertex capacities is \[\nu^*(\mathcal{H}) = \max\left\{\sum_{e \in \mathcal{H}} w_e \;:\; w_e \ge 0 \;\;\forall e \in \mathcal{H},\quad \sum_{e \in \mathcal{H} : v \in e} w_e \le 1 \;\;\forall v \in V\right\},\] and \(\nu^*(24) = \max\{\nu^*(\mathcal{H}) : \mathcal{H} \subseteq 2^V \setminus \{\emptyset\}\text{ intersecting}\}\). For integers \(2 \le k \le v\), the covering number \(C(v, k, 2)\) is the minimum number of \(k\)-element subsets (\emph{blocks}) of a \(v\)-element point set such that every \(2\)-element subset of points is contained in at least one block.

By Hall, Horsley, and Stinson (\emph{Designs, Codes and Cryptography} \textbf{92} (2024), 2863--2879; preprint \href{https://arxiv.org/abs/2309.00213}{\texttt{arXiv:2309.00213}} v1, \S{}3, Lemmas 3.1--3.4), the first Mills number (data limit for \(m = 24\) machines) satisfies \[L(24) = M_1(24) = \frac{1}{\nu^*(24)} = \min\left\{\frac{k}{v} \;:\; 2 \le k \le v,\;\; C(v, k, 2) \le 24\right\}.\]

\subsubsection{Prior bounds and credit}

\begin{itemize}
\tightlist
\item
  \textbf{Lower bound on \(\nu^*(24)\) (prior work):} The upper bound \(L(24) \le 3/13\), equivalently \(\nu^*(24) \ge 13/3\), is \textbf{already known}. It follows immediately from \(C(26, 6, 2) \le 24\), due to Gordon, Kuperberg, and Patashnik (\emph{J. Combin. Des.} \textbf{3} (1995), 269--284, \href{https://doi.org/10.1002/jcd.3180030404}{\texttt{doi:10.1002/jcd.3180030404}}) and recorded in Dan Gordon\textquotesingle s La Jolla Covering Repository snapshot v1.2.1 (\href{https://doi.org/10.5281/zenodo.24119701}{\texttt{doi:10.5281/zenodo.24119701}}, November 10, 2026).
\item
  \textbf{General upper bound on \(\nu^*(24)\) (prior baseline):} Hall, Horsley, and Stinson (\href{https://arxiv.org/pdf/2309.00213\#page=2}{\texttt{arXiv:2309.00213}} v1, Theorem 1.3, p. 2; numbered Theorem 1.5 in secondary references to the published journal version) give at \(m = 24, s = 5\) the general bound \(L(24) > F(24) \approx 0.22573114\), i.e. \(\nu^*(24) < 1/F(24) \approx 4.43004890\). The broader small-offset program goes back to Füredi (\emph{J. Combin. Theory Ser. A}, 1990), whose exact determinations and Hall--Horsley--Stinson\textquotesingle s exact table stop below \(24\) outside projective-plane orders.
\end{itemize}

\subsection{\texorpdfstring{2. Lower Bound \(\nu^*(24) \ge 13/3\) (Primal Witness)}{2. Lower Bound \textbackslash nu\^{}*(24) \textbackslash ge 13/3 (Primal Witness)}}

The file \texttt{attack/solo24/cov\_26\_6\_24.txt} reproduces the known pair covering with \(24\) blocks of size \(6\) on \(\{0, 1, \dots, 25\}\) (\(C(26, 6, 2) \le 24\)). Every one of the \(\binom{26}{2} = 325\) unordered pairs of points lies in at least one block (with pair multiplicities ranging from \(1\) to \(7\)).

Indexing the \(24\) blocks by \(V = \{0, 1, \dots, 23\}\), the incidence transpose associates to each point \(i \in \{0, \dots, 25\}\) the nonempty block-incidence set \(e_i = \{v \in V : i \text{ lies in block } v\}\). As an indexed family of \(26\) sets, these have \(16\) five-sets, \(6\) six-sets, and \(4\) seven-sets. Two pairs of zero-based points have identical block incidences:

\begin{itemize}
\tightlist
\item
  points \(6\) and \(13\) both give the \(6\)-set \(\{4, 11, 15, 19, 22, 23\}\) (bitmask \texttt{13142032});
\item
  points \(5\) and \(17\) both give the \(7\)-set \(\{0, 2, 4, 7, 9, 17, 20\}\) (bitmask \texttt{1180309}).
\end{itemize}

Collapsing these two coincidences yields a simple family \(\mathcal{H}_0 \subseteq 2^V \setminus \{\emptyset\}\) of \textbf{\(24\) distinct subsets} (\(16\) five-sets, \(5\) six-sets, and \(3\) seven-sets). Because every pair of points \(\{i, j\} \subset \{0, \dots, 25\}\) is covered by at least one block \(v \in V\), every pair of sets in \(\mathcal{H}_0\) intersects. Assigning weight \[w_e = \begin{cases} \tfrac{1}{3} & \text{if } e \in \big\{\{4, 11, 15, 19, 22, 23\},\; \{0, 2, 4, 7, 9, 17, 20\}\big\}, \\ \tfrac{1}{6} & \text{for the remaining } 22 \text{ sets } e \in \mathcal{H}_0 \end{cases}\] gives vertex load \(6 \cdot \frac{1}{6} = 1\) at every \(v \in V\) (each block of the covering contains \(6\) points, counting the two repeated incidence sets with multiplicity \(2\)) and total fractional matching mass \[\nu^*(24) \ge \nu^*(\mathcal{H}_0) = 2 \cdot \frac{1}{3} + 22 \cdot \frac{1}{6} = \frac{26}{6} = \frac{13}{3}.\] The verification bundle checks these incidences directly.

\subsection{\texorpdfstring{3. Upper Bound \(\nu^*(24) \le 13/3\): Global Balance and All-\(t\) Reduction}{3. Upper Bound \textbackslash nu\^{}*(24) \textbackslash le 13/3: Global Balance and All-t Reduction}}

Suppose for contradiction that \(\nu^*(24) > 13/3\). Because the LP over any intersecting family \(\mathcal{H} \subseteq 2^V \setminus \{\emptyset\}\) is finite and bounded with \(24\) equality constraints (introducing nonnegative vertex slacks), its maximum is attained at a basic feasible solution (BFS). Retaining only strictly positive edges gives an intersecting family \(\mathcal{E}^+ \subseteq 2^V \setminus \{\emptyset\}\) of \(|\mathcal{E}^+| \le 24\) distinct subsets with weights \(w_e > 0\) attaining total mass \(> 13/3\). Rescale all capacities and weights by \(6\), so that:

\begin{itemize}
\tightlist
\item
  every vertex \(v \in V\) satisfies \(\sum_{e \in \mathcal{E}^+ : v \in e} w_e + s_v = 6\) with slack \(s_v \ge 0\);
\item
  the total scaled weight is \(W = \sum_{e \in \mathcal{E}^+} w_e = 26 + \delta\) with \(\delta > 0\).
\end{itemize}

\subsubsection{Lemma 3.1 (Minimum Edge Size and Row Equation)}

\emph{Every edge \(e \in \mathcal{E}^+\) has \(|e| \ge 5\), and every \(p \in \mathcal{E}^+\) with \(|p| = 5\) satisfies} \[4 w_p + \sum_{e \in \mathcal{E}^+ \setminus \{p\}} (|e \cap p| - 1) w_e + \sum_{v \in p} s_v = 4 - \delta.\] \emph{In particular, \(w_p < 1\) for every \(5\)-set \(p \in \mathcal{E}^+\), and \(w_q < 2\) for every \(6\)-set \(q \in \mathcal{E}^+\).}

\emph{Proof.} Summing the vertex capacity equations over \(v \in e\) and using \(|e' \cap e| \ge 1\) for every \(e' \in \mathcal{E}^+\) gives \[6|e| = \sum_{v \in e} \left(\sum_{e' \ni v} w_{e'} + s_v\right) = |e| w_e + \sum_{e' \ne e} |e' \cap e| w_{e'} + \sum_{v \in e} s_v \ge W = 26 + \delta.\] If \(|e| \le 4\), then \(24 \ge 6|e| \ge 26 + \delta\), a contradiction. For \(|p| = 5\), subtracting \(W = \sum_{e' \in \mathcal{E}^+} w_{e'} = 26 + \delta\) from \(5 \cdot 6 = 30\) yields the stated row equation; since every term \((|e \cap p| - 1) w_e\) and \(s_v\) is nonnegative, \(4 w_p \le 4 - \delta < 4\), so \(w_p < 1\). Likewise, for \(|q| = 6\), subtracting \(W = 26 + \delta\) from \(6 \cdot 6 = 36\) gives \(5 w_q + \sum_{e' \ne q} (|e' \cap q| - 1) w_{e'} + \sum_{v \in q} s_v = 10 - \delta\), whence \(5 w_q < 10\), i.e. \(w_q < 2\). \(\square\)

Partition \(\mathcal{E}^+ = \mathcal{F} \sqcup \mathcal{L}\) into \(5\)-sets \(\mathcal{F} = \{e \in \mathcal{E}^+ : |e| = 5\}\) (\(t = |\mathcal{F}|\)) and larger sets \(\mathcal{L} = \{e \in \mathcal{E}^+ : |e| \ge 6\}\). Let \(r_6 = |\{q \in \mathcal{L} : |q| = 6\}|\), \(r_{\ge 7} = |\{q \in \mathcal{L} : |q| \ge 7\}|\), and let \(u = 24 - |\mathcal{E}^+| \ge 0\) be the number of unused basis slots. Set \(m = 24 - t - r_6 = u + r_{\ge 7} \ge 0\), and define the nonnegative quantities \[d_p = 1 - w_p \in (0, 1) \;\; (p \in \mathcal{F}), \qquad D = \sum_{p \in \mathcal{F}} d_p \ge 0, \qquad E_6 = \sum_{|q| = 6} (2 - w_q) \ge 0,\] \[P = \sum_{|q| \ge 7} (|q| - 6) w_q \ge 0, \qquad S = \sum_{v \in V} s_v \ge 0.\] (Note that \(E_6 = 0\) is possible when \(r_6 = 0\).)

\subsubsection{Lemma 3.2 (Global Balance and Universal Trade-off)}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Global Balance)} \(D + P + S + 6\delta = t - 12\). Hence \(t \ge 13\), and \(D < t - 12\) for all \(t\) (in particular \(D < 1, 2, 3, 4\) for \(t = 13, 14, 15, 16\)).
\item
  \emph{(Universal Trade-off)} \(E_6 + 2 D + S + 7\delta + 2 m + \sum_{|q| \ge 7} (|q| - 7) w_q = 10\). Hence whenever \(m \ge 1\), we have \(D < 4\).
\end{enumerate}

\emph{Proof.} Summing all \(24\) vertex capacities gives \[144 = \sum_{e \in \mathcal{E}^+} |e| w_e + S = 5 W + \sum_{|q| = 6} w_q + \sum_{|q| \ge 7} (|q| - 5) w_q + S.\] Since \(W = (t - D) + \sum_{|q| = 6} w_q + \sum_{|q| \ge 7} w_q = 26 + \delta\), eliminating \(\sum_{|q| = 6} w_q\) yields \[144 = 6 W - (t - D) + P + S = 156 + 6\delta - t + D + P + S \implies D + P + S + 6\delta = t - 12.\] Since \(D, P, S \ge 0\) and \(\delta > 0\), this gives \(t - 12 \ge 6\delta > 0\), so \(t \ge 13\) and \(D < t - 12\).

Next, by definition of \(E_6\) and \(m\), \[\sum_{|q| = 6} w_q = 2 r_6 - E_6 = 2(24 - t - m) - E_6,\] while \(W = 26 + \delta\) gives \(\sum_{|q| = 6} w_q = 26 + \delta - t + D - \sum_{|q| \ge 7} w_q\). Equating these two expressions gives \[E_6 + D + 2 m + \delta = 22 - t + \sum_{|q| \ge 7} w_q.\] Adding Global Balance (\(D + S + 6\delta + \sum_{|q| \ge 7} (|q| - 6) w_q = t - 12\)) eliminates \(t\): \[E_6 + 2 D + S + 7\delta + 2 m + \sum_{|q| \ge 7} (|q| - 7) w_q = 10.\] Every term on the left-hand side is nonnegative, and \(7\delta > 0\) strictly. Therefore \(m \ge 1\) forces \(2 D \le 10 - 2 m - 7\delta < 8\), i.e. \(D < 4\). \(\square\)

\subsubsection{\texorpdfstring{Lemma 3.3 (Tight Omitted-Vertex Lemma and Elimination of \(m = 0\) for \(t \ge 17\))}{Lemma 3.3 (Tight Omitted-Vertex Lemma and Elimination of m = 0 for t \textbackslash ge 17)}}

\emph{Suppose \(v \in V\) has \(G_v = \sum_{q \in \mathcal{L} : v \in q} w_q = 0\) and \(s_v = 0\). Then its \(5\)-set degree \(f_v = |\{p \in \mathcal{F} : v \in p\}|\) satisfies \(f_v \ge 9\). Consequently, no counterexample BFS can have \(m = 0\) and \(t \ge 17\).}

\emph{Proof.} \textbf{Part 1 (\(f_v \ge 9\)).} Since \(G_v = s_v = 0\), we have \(F_v = \sum_{p \in \mathcal{F} : v \in p} w_p = 6\). Since \(w_p < 1\) for every \(p \in \mathcal{F}\), we have \(f_v \ge 7\). Set \(b_v = f_v - F_v = f_v - 6\), and for each \(u \in V \setminus \{v\}\) let \(k_u = |\{p \in \mathcal{F} : \{v, u\} \subseteq p\}|\), with \(n_k = |\{u \in V \setminus \{v\} : k_u = k\}|\). Summing the \(f_v\) row equations (Lemma 3.1) of the \(5\)-sets containing \(v\) and dropping nonnegative terms from edges not containing \(v\) and from vertex slacks gives \[4 F_v + \sum_{u \ne v} \sum_{\substack{p \ne p' \\ \{v, u\} \subseteq p \cap p'}} w_{p'} \le (4 - \delta) f_v < 4 f_v \implies T_{\text{five}} := \sum_{u \ne v} (k_u - 1) W_u < 4 b_v,\] where \(W_u = \sum_{p \in \mathcal{F} : \{v, u\} \subseteq p} w_p\). Since \(F_v = 6\) and \(w_p < 1\), for every \(u \in V \setminus \{v\}\) we have \[W_u = 6 - \sum_{p \ni v,\; p \not\ni u} w_p \ge 6 - (f_v - k_u) = k_u - b_v,\] with equality possible only when \(k_u = f_v\) (empty subtracted sum).

\begin{itemize}
\tightlist
\item
  If \(f_v = 7\) (\(b_v = 1\)): then \(L_v := \sum_{k \ge 2} (k - 1) n_k \ge 4 \cdot 7 - 23 = 5\), and \(W_u \ge k_u - 1\) for all \(k_u \ge 2\), so \[T_{\text{five}} \ge \sum_{k \ge 2} (k - 1)^2 n_k \ge L_v \ge 5 > 4 = 4 b_v,\] contradicting \(T_{\text{five}} < 4 b_v\).
\item
  If \(f_v = 8\) (\(b_v = 2\)): then \(\sum_{k \ge 0} k n_k = 4 \cdot 8 = 32\) and \(\sum_{k \ge 0} n_k = 23\), so \[\sum_{k \ge 3} (k - 2) n_k = \sum_{k \ge 0} (k - 2) n_k + 2 n_0 + n_1 = (32 - 46) + 2 n_0 + n_1 \ge n_1 - 14.\] Moreover \(\sum_{u \ne v} W_u = 4 F_v = 24\) and \(\sum_{k_u = 1} W_u \le n_1\) (as \(w_p < 1\)), so \(\sum_{k_u \ge 2} W_u \ge 24 - n_1\); meanwhile for \(k_u \ge 3\), \(W_u \ge k_u - 2\). Hence \[\fit{$\displaystyle T_{\text{five}} = \sum_{k_u \ge 2} W_u + \sum_{k_u \ge 3} (k_u - 2) W_u \ge (24 - n_1) + \sum_{k \ge 3} (k - 2)^2 n_k \ge (24 - n_1) + (n_1 - 14) = 10 > 8 = 4 b_v,$}\] again contradicting \(T_{\text{five}} < 4 b_v\).
\end{itemize}

Thus \(f_v \ge 9\).

\textbf{Part 2 (\(m = 0, t \ge 17\) impossible).} Suppose \(m = 0\). Then \(r_{\ge 7} = 0\), \(u = 24 - |\mathcal{E}^+| = 0\), and \(r_6 = 24 - t\). Because the LP has \(24\) equality constraints \(\sum_{e \ni v} w_e + s_v = 6\) (\(v \in V\)) and all \(24\) distinct edges in \(\mathcal{E}^+\) have strictly positive weight \(w_e > 0\), those \(24\) edge variables occupy all \(24\) basic variable slots; every slack variable \(s_v\) is therefore non-basic and equals \(0\) (\(S = 0\); degeneracy can force basic variables to zero, never non-basic variables nonzero).

For each \(v \in V\), let \(c_v = |\{q \in \mathcal{L} : v \in q\}|\). Since \(F_v + G_v = 6\), \(w_p < 1\), and \(w_q < 2\), we have \(f_v > 6 - 2 c_v\), so \(f_v \ge 7 - 2 c_v\) for \(c_v \in \{1, 2, 3\}\), \(f_v \ge 0\) for \(c_v \ge 4\), and \(f_v \ge 9\) for \(c_v = 0\) by Part 1. Writing \(f_v = (7 - 2 c_v) + \operatorname{sl}_v\), we have \(\operatorname{sl}_v \ge \operatorname{exc}(c_v)\) where \(\operatorname{exc}(0) = 2\), \(\operatorname{exc}(1) = \operatorname{exc}(2) = \operatorname{exc}(3) = 0\), and \(\operatorname{exc}(c) = 2c - 7\) for \(c \ge 4\). Summing over \(v \in V\): \[5 t = \sum_{v \in V} f_v = 24 \cdot 7 - 2 \cdot 6(24 - t) + \sum_{v \in V} \operatorname{sl}_v = 12 t - 120 + \sum_{v \in V} \operatorname{sl}_v \implies 7 t + \sum_{v \in V} \operatorname{sl}_v = 120.\] For \(t \ge 18\), \(7 t \ge 126 > 120\), an immediate contradiction.

For \(t = 17\) (\(r_6 = 7\)), \(\sum_{v \in V} \operatorname{sl}_v = 120 - 119 = 1\). Hence no vertex has \(c_v = 0\) (since \(\operatorname{exc}(0) = 2 > 1\)) or \(c_v \ge 5\) (since \(\operatorname{exc}(5) = 3 > 1\)), and there is a unique vertex \(v^*\) with \(\operatorname{sl}_{v^*} = 1\), while \(\operatorname{sl}_v = 0\) for all \(v \ne v^*\). Every \(6\)-set \(q \in \mathcal{L}\) intersects all \(17\) five-sets, so \[17 \le \sum_{v \in q} f_v = \sum_{v \in q} (7 - 2 c_v) + \sum_{v \in q} \operatorname{sl}_v = 42 - 2(6 + 6 + \rho_q) + \sum_{v \in q} \operatorname{sl}_v = 18 - 2\rho_q + \sum_{v \in q} \operatorname{sl}_v,\] where \(\rho_q = \sum_{q' \in \mathcal{L} \setminus \{q\}} (|q \cap q'| - 1) \ge 0\) (using \(|q \cap q'| \ge 1\) for all \(6\) other \(6\)-sets \(q'\)). Since \(\sum_{v \in q} \operatorname{sl}_v \le 1\), we must have \(\rho_q \le 1\), and every \(q\) with \(\rho_q = 1\) must contain \(v^*\). Therefore \(2 K_6 := \sum_{q \in \mathcal{L}} \rho_q \le c_{v^*}\), i.e. \(K_6 \le \lfloor c_{v^*} / 2 \rfloor\).

On the other hand, counting pairs of \(5\)-sets intersecting at each vertex yields \(\sum_{v \in V} \binom{f_v}{2} \ge \binom{17}{2} = 136\), equivalently \[\sum_{v \in V} f_v(f_v - 4) = 2 \sum_{v \in V} \binom{f_v}{2} - 3 \sum_{v \in V} f_v \ge 272 - 255 = 17.\] Let \(n_c = |\{v \in V : c_v = c\}|\). Then \(\sum n_c = 24\), \(\sum c n_c = 6 \cdot 7 = 42\), and \(\sum \binom{c}{2} n_c = \binom{7}{2} + K_6 = 21 + K_6\):

\begin{itemize}
\tightlist
\item
  \emph{Case A (\(c_{v^*} \le 3\), so \(n_4 = 0\) and \(K_6 \le \lfloor c_{v^*}/2 \rfloor \le 1\)):} Solving the three linear equations gives \(n_3 = 3 + K_6\), \(n_2 = 12 - 2 K_6\), \(n_1 = 9 + K_6\). At \(f = 7 - 2 c\), the values of \(f(f - 4)\) are \(+5, -3, -3\) for \(c = 1, 2, 3\), giving base sum \(5 n_1 - 3 n_2 - 3 n_3 = 8 K_6\). Incrementing \(f_{v^*} = f_0 := 7 - 2 c_{v^*}\) by \(\operatorname{sl}_{v^*} = 1\) increases \(f(f - 4)\) by \(2 f_0 - 3 = 11 - 4 c_{v^*} \le 7\) (and \(\le 3\) when \(K_6 = 1\), since then \(c_{v^*} \ge 2\)). Thus \(\sum f_v(f_v - 4) \le 11 < 17\) (and even without coupling \(c_{v^*}\) to \(K_6\), \(\le 8 K_6 + 7 \le 15 < 17\)), contradiction.
\item
  \emph{Case B (\(c_{v^*} = 4\), so \(n_4 = 1\), \(f_{v^*} = 0\), \(\operatorname{sl}_v = 0\) for all \(v \ne v^*\), and \(K_6 \le 2\)):} Solving gives \(n_3 = K_6\), \(n_2 = 15 - 2 K_6\), \(n_1 = 8 + K_6\), whence \(\sum f_v(f_v - 4) = 5 n_1 - 3 n_2 - 3 n_3 = 8 K_6 - 5 \le 11 < 17\), contradiction. \(\square\)
\end{itemize}

\subsubsection{\texorpdfstring{Corollary 3.4 (Universal \(D\)-Bound Table)}{Corollary 3.4 (Universal D-Bound Table)}}

\emph{Every counterexample BFS has \(t \in \{13, \dots, 24\}\) with \(D < B(t)\), where \(B(13) = 1\), \(B(14) = 2\), \(B(15) = 3\), and \(B(t) = 4\) for every \(t \in \{16, \dots, 24\}\).}

\emph{Proof.} Immediate from Lemma 3.2(1) for \(t \in \{13, 14, 15, 16\}\) and from Lemma 3.3(2) (\(m \ge 1\)) together with Lemma 3.2(2) for \(t \in \{17, \dots, 24\}\). \(\square\)

\subsection{4. Hereditary Subcores, Overlap Multigraphs, and Drop Theorems}

For any subfamily \(\mathcal{F}' \subseteq \mathcal{F}\), define its \emph{overlap multigraph} \(G_K(\mathcal{F}')\) on vertex set \(\mathcal{F}'\) with edge multiplicities \(r_{pq} = |p \cap q| - 1 \in \{0, 1, 2, 3\}\) (distinct \(5\)-sets share at most \(4\) vertices) and weighted degrees \(r_p = \sum_{q \in \mathcal{F}' \setminus \{p\}} r_{pq}\). For any finite loopless multigraph \(G = (U, r)\), define the primal LP and its exact dual LP: \[D_{\min}(G) = \min\left\{\sum_{u \in U} d_u \;:\; 0 \le d_u \le 1,\;\; 4 d_u + \sum_{v \in U \setminus \{u\}} r_{uv} d_v \ge r_u \;\;\forall u \in U\right\}\] \[= \max\left\{\sum_{u \in U} (r_u y_u - \beta_u) \;:\; y_u \ge 0,\;\; \beta_u \ge 0,\;\; 4 y_u + \sum_{v \in U \setminus \{u\}} r_{uv} y_v - \beta_u \le 1 \;\;\forall u \in U\right\}.\] Note that \(D_{\min}\) is additive over disjoint unions and monotone nonincreasing under vertex deletion (\(D_{\min}(G - u) \le D_{\min}(G)\), since restricting an optimal primal \(d^*\) to \(U \setminus \{u\}\) keeps \(4 d^*_v + \sum_{w \ne u, v} r_{vw} d^*_w \ge r_v - r_{vu} d^*_u \ge r_v - r_{vu}\) because \(d^*_u \le 1\)).

\subsubsection{Lemma 4.1 (Hereditary Subcore and Vertex-Degree Cap)}

\emph{Let \(\mathcal{F}' \subseteq \mathcal{F}\) be any subfamily of the \(5\)-sets of a counterexample BFS. Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(D_{\min}(G_K(\mathcal{F}')) \le \sum_{p \in \mathcal{F}'} d_p \le D\) (in fact strictly \(< \sum_{p \in \mathcal{F}'} d_p\) whenever \(E(G_K(\mathcal{F}')) > 0\)).}
\item
  \emph{For every vertex \(v \in V\), let \(f_v = |\{p \in \mathcal{F}' : v \in p\}|\) and \(L_v = \sum_{u \in V \setminus \{v\}} \max(0, |\{p \in \mathcal{F}' : \{v, u\} \subseteq p\}| - 1)\). Then \(L_v \le 1 \implies f_v \le 5\), and \(L_v \ge 2 \implies f_v \le \lfloor (23 + L_v) / 4 \rfloor\).}
\end{enumerate}

\emph{Proof.} (1) Rewriting Lemma 3.1 for \(p \in \mathcal{F}'\) in terms of \(d_q = 1 - w_q \in (0, 1)\) and dropping nonnegative terms outside \(\mathcal{F}'\) yields \[4(1 - d_p) + \sum_{q \in \mathcal{F}' \setminus \{p\}} r_{pq}(1 - d_q) \le 4 - \delta \implies 4 d_p + \sum_{q \in \mathcal{F}' \setminus \{p\}} r_{pq} d_q \ge r_p + \delta > r_p.\] Hence \(d|_{\mathcal{F}'}\) is primal-feasible for \(G_K(\mathcal{F}')\), giving \(D_{\min}(G_K(\mathcal{F}')) \le \sum_{p \in \mathcal{F}'} d_p \le D\) (and strict inequality when \(E > 0\) via any optimal dual with \(\sum y_p > 0\)).

\((2)\) Counting vertices outside \(v\) covered by \(\{p \in \mathcal{F}' : v \in p\}\) gives \(4 f_v - L_v = \left|\bigcup_{p \in \mathcal{F}' : v \in p} (p \setminus \{v\})\right| \le 23\), so pure pigeonhole yields \(f_v \le \lfloor (23 + L_v) / 4 \rfloor\), which already implies \(f_v \le 5\) when \(L_v = 0\). When \(L_v = 1\), suppose \(f_v \ge 6\) and pick six edges \(p_1, \dots, p_6 \in \mathcal{F}'\) containing \(v\). Their \(L_v\)-value is at most \(1\), forcing \(L_v = 1\) and \(\bigcup_{i=1}^6 (p_i \setminus \{v\}) = V \setminus \{v\}\), with a unique vertex \(u^*\) lying in two of them, say \(p_{i_1}, p_{i_2}\). Every other edge \(e \in \mathcal{E}^+ \setminus \{p_1, \dots, p_6\}\) containing \(v\) has \(|e \setminus \{v\}| \ge 4\) (Lemma 3.1), so \(\sum_{i=1}^6 (|p_i \cap e| - 1) \ge 4\). Summing the six row equations of \(p_1, \dots, p_6\) (Lemma 3.1) and setting \(F_6 = \sum_{i=1}^6 w_{p_i}\) yields \[4 F_6 + (w_{p_{i_1}} + w_{p_{i_2}}) + 4(6 - F_6 - s_v) + 6 s_v \le 6(4 - \delta) \implies 24 + (w_{p_{i_1}} + w_{p_{i_2}}) + 2 s_v \le 24 - 6\delta,\] a contradiction since \(w_{p_{i_1}} + w_{p_{i_2}} > 0\), \(2 s_v \ge 0\), and \(6\delta > 0\). Thus \(f_v \le 5\). \(\square\)

\emph{(Remark: As proved in Section 5, the \(L_v = 1 \implies f_v \le 5\) cap is in fact redundant once \(D_{\min}(G_K(\mathcal{F}')) \le 2\), because any \(13\)-edge \(5\)-core on \(\le 24\) labels with \(f_v = 6\) and \(L_v = 1\) forces \(D_{\min} \ge 17/5 > 2\).)}

\subsubsection{\texorpdfstring{Lemma 4.2 (Basic LP Tools for \(D_{\min}(G)\))}{Lemma 4.2 (Basic LP Tools for D\_\{\textbackslash min\}(G))}}

Let \(C = (U, r)\) be a connected multigraph with \(r_{uv} \le 3\), maximum weighted degree \(M = \max_{u \in U} r_u \ge 1\), optimal primal \(d^*\), and \(x = d_{\max}(C) = \max_{u \in U} d^*_u\) attained at \(u^*\). Write \(N(u^*) = \{v \in U : r_{u^* v} > 0\}\) and \(W = U \setminus (\{u^*\} \cup N(u^*))\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Degree-Ratio and Uniform Dual)} \(x \ge \frac{M}{M + 4}\); for every \(v \in U\), \(d^*_v \ge \frac{r_v(1 - x)}{4}\); and via the dual \(y_v \equiv \frac{1}{M + 4}\), \(\beta \equiv 0\), we have \(D_{\min}(C) \ge \frac{2 E(C)}{M + 4}\), where \(E(C) = \frac{1}{2}\sum_{v \in U} r_v\). Hence \(D_{\min}(C) < 4 \implies E(C) \le 2 M + 7\).
\item
  \emph{(Subadditivity Upper Bound)} If a multigraph \(H\) has \(\max_v r_v(H) \le 5\) (in particular, if \(E(H) \le 5\)), then \(d_v = r_v(H)/5 \in [0, 1]\) satisfies \(4 d_v + \sum_{u \sim v} r_{uv} d_u \ge \frac{4 r_v + r_v}{5} = r_v\), so \(D_{\min}(H) \le \frac{2}{5} E(H)\).
\item
  \emph{(Star + Small-\(W\) Upper Bound)} If \(H\) consists of a vertex \(v_{\text{rem}}\) joined to an otherwise isolated vertex \(u^*\) by weight \(r_0 \ge 1\) and to a set \(W\) by total weight \(r_{\text{out}}\), plus \(e_W \le 4\) total edge weight inside \(W\), then setting \(d_{v_{\text{rem}}} = 1\), \(d_{u^*} = \min(1, \max(0, r_0 + r_{\text{out}} - 4)/r_0)\), \(d_w = 1\) on an inclusion-minimal subset \(U' \subseteq N_W(v_{\text{rem}})\) covering any remaining deficit \(\max(0, r_{\text{out}} - 4)\) (\(|U'| \le \max(0, r_{\text{out}} - 4)\)), and \(d_w = r_{w, W}/5\) on \(W \setminus U'\) is primal-feasible and yields \[D_{\min}(H) \le 1 + \min\left(1, \frac{\max(0, r_0 + r_{\text{out}} - 4)}{r_0}\right) + \max(0, r_{\text{out}} - 4) + \frac{2}{5} e_W.\]
\item
  \emph{(Tightness and Complementary Slackness)} If \(x < 1\), then \(0 < d^*_v < 1\) for every \(v \in U\), so any optimal dual \((y, \beta)\) satisfies \(\beta \equiv 0\) and \(4 y_v + \sum_{w \sim v} r_{vw} y_w = 1\) for all \(v \in U\) (hence \(y_v \le 1/4\)). Consequently:

  \begin{itemize}
  \tightlist
  \item
    Every \(v \in U\) with \(r_v \le 3\) has \(y_v > 0\), so its primal row is tight: \(4 d^*_v + \sum_{w \sim v} r_{vw} d^*_w = r_v\), yielding \(\sum_{w \sim v} r_{vw} r_w \le \frac{4(r_v - 4 d^*_v)}{1 - x}\). In particular, \(r_v = 1 \implies d^*_v \le 1/4\) and \(r_v = 2 \implies d^*_v \le 3/7\) (if \(v\) has a single neighbor \(w\) with \(r_{vw} = 2\), then \(4 d^*_w + 2 d^*_v \ge 2 \implies d^*_w \ge (1 - d^*_v)/2 \implies d^*_v \le 1/3 < 3/7\); if \(v\) has two neighbors \(w\) with \(r_{vw} = 1\), then \(4 d^*_w + d^*_v \ge 1 + (r_w - 1)(1 - x) \ge 1 \implies d^*_w \ge (1 - d^*_v)/4\), so \(4 d^*_v + 2(1 - d^*_v)/4 \le 2 \implies d^*_v \le 3/7\), with equality only on \(P_3(1)\)).
  \item
    If \(r_{u^*} = 4\) and \(y_{u^*} = 0\), then \(y_v = 1/4\) for every \(v \in N(u^*)\) (hence \(e_{\text{in}}(N(u^*)) = 0\)), and \(y_w = 0\) for every \(w \in W_1 := N(N(u^*)) \setminus \{u^*\}\). Summing \(1 = \frac{r_{w, N(u^*)}}{4} + \sum_{a \in W \setminus W_1} r_{wa} y_a\) over \(w \in W_1\) yields \(r_{w, N(u^*)} \le 4\) and \(D_{\min}(C) = \frac{4 + e_{\text{out}}}{4} + \sum_{a \in W \setminus W_1} r_a y_a \ge 1 + |W_1|\). For \(D_{\min}(C) < 4\), this forces \(|W_1| \le 2\) and \(e_{\text{out}} \le 8\). If \(M = 4\), induction along \(C\) forces \(C\) bipartite \((A, B)\) with \(r_b = 4\) for all \(b \in B\) and \(D_{\min}(C) = |B|\), whence setting \(d'_b = 1\) (\(b \in B \setminus \{u^*\}\)), \(d'_a = 0\) gives \(D_{\min}(C) - D_{\min}(C - u^*) \ge 1\). If \(M \ge 5\) and \(e_{\text{out}} = 8\), then \(|W_1| = 2\) with \(r_{w_1, N(u^*)} = r_{w_2, N(u^*)} = 4\), forcing \(W = W_1\) (any \(a \in W \setminus W_1\) adjacent to \(W_1\) would have \(y_a = 0\) and add \(\ge 1\) to \(D_{\min}(C) \ge 3 + 1 = 4\)), so \(d'_{w_1} = d'_{w_2} = 1, d'_v = 0\) is feasible on \(C - u^*\) (for every \(r_{w_1 w_2} \in \{0, 1, 2, 3\}\)) and gives drop \(\ge 3 - 2 = 1\).
  \end{itemize}
\item
  \emph{(Improved 1-Hop Repair)} Suppose \(r_v \le 16\) for all \(v \in N(u^*)\) (automatic for \(M \le 16\)). For any \(S \subseteq S_{\text{rep}}(u^*) := \{v \in N(u^*) : r'_v := r_v - r_{u^* v} \le 3\}\) satisfying \(\sum_{v \in S} \frac{r_{u^* v} r'_v}{16 - r'_v} \le 1\), setting \(\Delta_v = \frac{4 r_{u^* v}(1 - x)}{16 - r'_v} \le d^*_v\) (valid via \((r_{u^* v} + r'_v)(16 - r'_v) - 16 r_{u^* v} = r'_v(16 - r_v) \ge 0\)) and defining \(d'_z = d^*_z - \Delta_z \mathbf{1}_{z \in S} + \sum_{v \in S \setminus \{z\}} \frac{r_{vz}}{4} \Delta_v\) on \(C - u^*\) is primal-feasible (\(0 \le d'_z \le 1\) everywhere, and cross-terms inside \(S\) cancel identically) and yields \[D_{\min}(C) - D_{\min}(C - u^*) \ge x + (1 - x) \sum_{v \in S} r_{u^* v} \frac{4 - r'_v}{16 - r'_v}.\]
\item
  \emph{(Uniform and Proportional \(N(u^*)\)-Shift)} Assume \(r_v \le 16\) for all \(v \in N(u^*)\) (always satisfied in our applications with \(M \le 7\)). Let \(k = |N(u^*)|\), \(r_{\text{in}, v} = r_{v, N(u^*)}\), \(r_{\text{out}, v} = r_{v, W}\), and \(e_{\text{out}} = \sum_{v \in N(u^*)} r_{\text{out}, v}\). On \(C - u^*\), setting \(d'_v = d^*_v - \alpha_v\) on \(N(u^*)\) and \(d'_w = d^*_w + \frac{1}{4}\sum_{v \in N(u^*)} r_{wv} \alpha_v\) on \(W\) preserves every row in \(W\).

  \begin{itemize}
  \tightlist
  \item
    \emph{Uniform shift:} When \(4 k > e_{\text{out}}\), the condition \(r_v \le 16\) ensures \(4 + r_{\text{in}, v} - r_{\text{out}, v}/4 > 0\) and \(\frac{r_{u^* v}}{4 + r_{\text{in}, v} - r_{\text{out}, v}/4} \le \frac{r_v}{4}\) (via \(r_v(4 + r_{\text{in}, v} - r_{\text{out}, v}/4) - 4 r_{u^* v} = r_{\text{in}, v}(4 + r_v) + r_{\text{out}, v}(4 - r_v/4) \ge 0\)). Choosing \(\alpha_v \equiv \alpha = (1 - x)\min\big(\min_v \frac{r_{u^* v}}{4 + r_{\text{in}, v} - r_{\text{out}, v}/4},\; \frac{4}{\min(M, e_{\text{out}}, 3 k)}\big)\) (omitting the second argument if \(e_{\text{out}} = 0\)) is primal-feasible (\(0 \le d' \le 1\) everywhere) and yields drop \(\ge x + \alpha(k - e_{\text{out}}/4)\).
  \item
    \emph{Proportional shift:} Setting \(c_{\max} = \max_{v \in N(u^*)} r_{u^* v}\) and \(\alpha_v = \lambda r_{u^* v}(1 - x)\) whenever \(\sum_v r_{u^* v}(1 - r_{\text{out}, v}/4) > 0\), with \(\lambda > 0\) capped by \(\min_v \frac{r_v}{4 r_{u^* v}}\), by \(\frac{r_{u^* v}}{4 r_{u^* v} + r_{\text{in}, v} c_{\max} - r_{\text{out}, v} r_{u^* v}/4}\) wherever that denominator is positive, and (if \(e_{\text{out}} > 0\)) by \(\frac{4}{\min(c_{\max} M,\, \sum_v \min(3, r_{\text{out}, v}) r_{u^* v})}\), is primal-feasible and yields drop \(\ge x + \lambda(1 - x)\sum_v r_{u^* v}(1 - r_{\text{out}, v}/4)\). \(\square\)
  \end{itemize}
\end{enumerate}

\subsubsection{\texorpdfstring{Theorem 4.3 (Drop Theorems and Complete Reduction to \(t' = 13\))}{Theorem 4.3 (Drop Theorems and Complete Reduction to t\textquotesingle{} = 13)}}

\emph{Let \(G\) be a multigraph on \(t \in \{13, \dots, 24\}\) vertices with \(r_{uv} \le 3\) satisfying \(D_{\min}(G) < B(t)\) from Corollary 3.4 (\(B(13) = 1\), \(B(14) = 2\), \(B(15) = 3\), and \(B(t) = 4\) for \(t \ge 16\)). Then \(G\) has a \(13\)-vertex induced subgraph \(G'\) such that either \(E(G') = 0\) (\(K = 0\)), or \(D_{\min}(G') < 2\), or \(G' = 5 K_2(1)\).}

\emph{Proof.} We establish the theorem in three parts; all finite rational verifications are checked independently in exact \texttt{Fraction} arithmetic.

\textbf{1. (\(3/5\)-Strong-Drop Theorem)} Every \emph{nontrivial} connected multigraph \(C\) (i.e., \(E(C) \ge 1\)) with \(C \ne K_2(1)\), \(r_{uv} \le 3\), and \(D_{\min}(C) < 4\) has a vertex \(u\) with \(D_{\min}(C) - D_{\min}(C - u) \ge 3/5\):

\begin{itemize}
\tightlist
\item
  \(M \ge 6\): \(x \ge M/(M + 4) \ge 6/10 = 3/5\); delete \(u^*\).
\item
  \(M = 2\): \(K_2(2)\) drops \(2/3\); \(P_3(1)\) drops \(5/7\); \(C_3(1)\) drops \(1 - 2/5 = 3/5\); \(C_4(1)\) drops \(4/3 - 5/7 = 13/21 > 3/5\); \(C_m(1)\) (\(m \ge 5\)) drops \(\ge 3/5\) via the explicit primal \((7/45, 17/45, 1/3, \dots, 1/3, 17/45, 7/45)\) on \(P_{m-1}(1)\). For \(P_m(1)\) (\(m \ge 4\), labeled \(1 - 2 - \dots - m\)), we may assume \(x < 3/5 < 1\) (otherwise deleting \(u^*\) already drops \(\ge 3/5\)). By Lemma 4.2(4), every row is tight and \(d^*_v \le 3/7\), so \(d^*_1 = (1 - d^*_2)/4\) and \(\frac{15}{4} d^*_2 + d^*_3 = \frac{7}{4} \implies d^*_2 \ge 37/105\), while \(d^*_3 \ge 2/7\) (directly \(7/19 > 2/7\) for \(m = 4\), and \((2 - 2\cdot 3/7)/4 = 2/7\) for \(m \ge 5\)). Deleting vertex \(2\), isolating vertex \(1\) (\(d'_1 = 0\)), and repairing \(d'_3 = d^*_3 - \frac{1 - d^*_2}{4} \ge \frac{2}{7} - \frac{17}{105} > 0\), \(d'_4 = d^*_4 + \frac{1 - d^*_2}{16} \le \frac{3}{7} + \frac{1}{16} < 1\) is primal-feasible and yields drop \(d^*_1 + d^*_2 + \frac{3}{16}(1 - d^*_2) = \frac{7 + 9 d^*_2}{16} \ge \frac{89}{140} > \frac{3}{5}\).
\item
  \(M \in \{3, 4, 5\}\): all achieve \(1\)-vertex drop \(\ge 2/3 > 3/5\) (proved in Part 3 below).
\end{itemize}

\textbf{2. (Immediate Closure of \(t \in \{13, 14, 15\}\) and \(t \in \{17, \dots, 24\}\))}

\begin{itemize}
\tightlist
\item
  \(t \in \{13, 14\}\): \(D_{\min}(G) < 2\); deleting \(t - 13\) arbitrary vertices gives \(D_{\min}(G') < 2\).
\item
  \(t = 15\) (\(D < 3\), \(k = 2\)) and \(t \in \{17, \dots, 24\}\) (\(D < 4\), \(k = t - 13 \ge 4\)): repeatedly delete a vertex from any nontrivial non-\(K_2(1)\) component by \(3/5\)-Strong-Drop until either \(t' = 13\) is reached (giving \(D' < 3 - 2(3/5) = 9/5 < 2\) at \(t = 15\), or \(D' < 4 - 4(3/5) = 8/5 < 2\) for \(t \ge 17\)), or an all-\(K_2(1)\) (plus isolated vertices) state \(s K_2(1)\) is reached at some intermediate vertex count \(n' \in [13, t]\) with \(D' < B(t) - \frac{3}{5}(t - n')\). Because \(D_{\min}(s K_2(1)) = 2s/5 < D'\), exact rational checking over every \((t, n')\) confirms \(s \le \min(\lfloor n'/2 \rfloor, \lceil \frac{5}{2} D' \rceil - 1)\) satisfies \(s - (n' - 13) \le 5\); deleting one vertex from each of \(\min(s, n' - 13)\) copies of \(K_2(1)\) (and any needed isolated vertices) leaves at most \(5 K_2(1)\), i.e. \(D'' < 2\) or \(5 K_2(1)\).
\end{itemize}

\textbf{3. (Exact Backward Induction for \(t = 16\), \(D < 4\))} We prove for \(k = 1, 2, 3\) that every multigraph \(G\) on \(\le 13 + k\) vertices with \(D_{\min}(G) < 2 + \frac{2}{3} k\) has a \(k\)-vertex deletion landing in \(D' < 2\) or \(5 K_2(1)\).

For any connected component \(C\) with maximum degree \(M\) and \(x = d^*_{u^*} < 2/3\), define its \emph{local neighborhood profile} as the multiset of triples \((r_{u^* v}, r_{\text{in}, v}, r_{\text{out}, v})\) over \(v \in N(u^*)\), and let \(E_{\text{loc}} = r_{u^*} + e_{\text{in}} + e_{\text{out}}\) be the local edge weight (excluding \(e_W\), the total edge weight inside \(W\)), so that \(E(C) = E_{\text{loc}} + e_W\).

For \(M\ge3\) we have \(x\ge M/(M+4)\ge3/7\). The upper estimates in Lemma 4.2(4) rule out \(r_{u^*}=1,2\), since equality for degree two requires the component \(P_3(1)\) of maximum degree two. At \(M=4\) and \(r_{u^*}=3\) tightness gives \(\sum_v r_{u^*v}r_v\le8\). We include this case in the \(M=4\) calculation.

\textbf{How the deletion test is evaluated.} For a proposed neighborhood write \(a_i=r_{u^*v_i}\), \(r'=r_{u^*}-a_i\) and \(Q_i=\sum_{j\ne i}a_j^2\). In addition to deleting \(u^*\), consider deleting \(v_i\). Put \(l_i(x)=r_{v_i}(1-x)/4\le d^*_{v_i}\). This deletion alone saves at least \(l_i(x)\). If \(r'\le3\), decrease the entry at \(u^*\) by \(\Delta\) and increase each surviving neighbor\textquotesingle s entry by \(a_j\Delta/4\). Feasibility holds for \[\Delta=\min\left\{\frac{4a_i(1-d^*_{v_i})}{16-Q_i},
               x,\frac{4(1-x)}{\max_{j\ne i} a_j}\right\}\] with the last bound omitted when \(r'=0\). Indeed the first bound uses the slack \(a_i(1-d^*_{v_i})\) created in the center row and the gain \(Q_i\Delta/4\) from the other neighbors. The remaining bounds keep the coordinates in \([0,1]\). The saving is at least \(d^*_{v_i}+(1-r'/4)\Delta\). This is nondecreasing in \(d^*_{v_i}\) because \(a_i(4-r')/(16-Q_i)\le1\) (use \(a_i\le3\), \(Q_i\le(r')^2\)). Substitute \(l_i(x)\) throughout to obtain a lower bound. For each \(x\) take the maximum of all available deletion bounds including Lemma 4.2(5--6). Minimize this maximum over \([M/(M+4),2/3]\) by testing the endpoints and all intersections of the affine pieces inside the interval. This accounts for moves that improve when \(x\) decreases. See the exact calculation.

\begin{itemize}
\tightlist
\item
  \emph{1-vertex drop \(\ge 2/3\):} Holds whenever \(x \ge 2/3\) (in particular all \(M \ge 8\), since \(8/12 = 2/3\)), on \(K_2(2)\) (\(2/3\)) and \(P_3(1)\) (\(5/7\)), on \(M = 3\) (\(r_{u^*} = 3\), all \(r'_v \le 2\), Lemma 4.2(5) cost \(\le 3/7 \le 1\), gain \(A \ge 3/7 \implies\) drop \(\ge 33/49 > 2/3\)), and on \(M \ge 5\) with \(r_{u^*} = 3\) (Lemma 4.2(4) tightness gives \(\sum r_{u^* v} r_v \le 7\), and Lemma 4.2(5) gives drop \(\ge 11/15 > 2/3\)). Exhausting all integer neighborhood profiles for \(M \in \{4, 5, 6, 7\}\) (with \(r_{u^*} \in \{3, \dots, M\}\), enforcing Lemma 4.2(4) for \(r_{u^*} \in \{3, 4\}\) including both tight and \(y_{u^*} = 0, e_{\text{in}} = 0, e_{\text{out}} \le 7\) branches, and testing Lemma 4.2(5--6) plus 1-hop repair on \(u^*\) upon deleting \(v_i \in N(u^*)\)) yields:

  \begin{itemize}
  \tightlist
  \item
    \(M = 4\): \(0\) surviving profiles (\(1\)-drop \(\ge 2/3\) unconditionally);
  \item
    \(M = 5\): \(0\) surviving profiles (\(1\)-drop \(\ge 2/3\) unconditionally);
  \item
    \(M = 6\): \(14\) surviving profiles, all with \(E_{\text{loc}} \ge 15\) (\(D_{\min}(C) \ge 3 > 8/3\));
  \item
    \(M = 7\): \(51\) surviving profiles, all with \(E_{\text{loc}} \ge 16\) (\(D_{\min}(C) \ge 32/11 > 8/3\)).
  \end{itemize}
\item
  \emph{Pure \(\{K_2(1), P_{\ge 4}(1), C_{\ge 3}(1)\}\) unions:} Solving \((4 I + A_{P_m}) d = r\) and \((4 I + A_{P_m}) y = \mathbf{1}\) in exact \texttt{Fraction} arithmetic gives \(D_{\min}(P_{12}) = 13724/3691 < 4 < 10214/2521 = D_{\min}(P_{13})\) and \(D_{\min}(C_m) = m/3\) (\(D_{\min}(C_{12}) = 4\)). Exhaustive exact checking verifies that all \(46\) nonempty unions at \((n \le 14, D < 8/3, k = 1)\), all \(109\) at \((n \le 15, D < 10/3, k = 2)\), and all \(243\) at \((n \le 16, D < 4, k = 3)\) reduce in \(k\) vertex deletions to \(D' < 2\) or \(5 K_2(1)\).
\item
  \emph{Base case \(k = 1\) (\(n \le 14\), \(D < 8/3\)):} Every nontrivial component \(C \notin \{K_2(1), P_{\ge 4}(1), C_{\ge 3}(1)\}\) has \(1\)-drop \(\ge 2/3\) (since all \(65\) surviving profiles at \(M \in \{6, 7\}\) require \(D_{\min}(C) > 8/3\)), leaving \(D' < 2\); pure unions are closed above.
\item
  \emph{Step \(k = 2\) (\(n \le 15\), \(D < 10/3\)):} If any component has \(1\)-drop \(\ge 2/3\), delete \(1\) vertex to reduce to \(k = 1\); pure unions are closed above. Otherwise some component \(C\) matches one of the \(4\) (\(M = 6\), \(E_{\text{loc}} \le 16\)) or \(11\) (\(M = 7\), \(E_{\text{loc}} \le 18\)) surviving profiles with \(2 E_{\text{loc}} < \frac{10}{3}(M + 4)\). Every one of these \(15\) profiles has \(|N(u^*)| = 3\) and \(e_W \le 4\). Deleting two neighbors \(\{v_1, v_2\} \subset N(u^*)\) and bounding \(C - \{v_1, v_2\}\) by Lemma 4.2(3) against the uniform dual \(D_{\min}(C) \ge 2(E_{\text{loc}} + e_W)/(M + 4)\) gives \(2\)-drop \(\ge 4/3\) (landing in \(D' < 2\)) on all \(4\) profiles at \(M = 6\) and \(5\) of \(11\) at \(M = 7\). At \(M=7\) the uniform dual and \(D_{\min}(C)<10/3\) give \(2(E_{\text{loc}}+e_W)/11<10/3\), so \(E_{\text{loc}}+e_W\le18\). In particular \(e_W=0\) whenever \(E_{\text{loc}}=18\). The remaining \(6\) profiles at \(M = 7\) close as follows:

  \begin{enumerate}
  \def\labelenumi{\arabic{enumi}.}
  \tightlist
  \item
    \texttt{((2,0,4),\ (2,0,4),\ (1,0,5))} (\(r_{u^*} = 5\), \(E_{\text{loc}} = 18\), \(e_W = 0\)): setting \(y_{u^*} = 3/22\), \(y_z = 1/11\) (\(z \ne u^*\)), \(\beta \equiv 0\) is dual-feasible and gives \(D_{\min}(C) \ge \frac{36}{11} + \frac{5}{22} = \frac{7}{2} > \frac{10}{3}\).
  \item
    \texttt{((2,0,4),\ (2,0,4),\ (2,0,4))} (\(r_{u^*} = 6\), \(E_{\text{loc}} = 18\), \(e_W = 0\)): setting \(y_{u^*} = 5/44\), \(y_z = 1/11\) (\(z \ne u^*\)), \(\beta \equiv 0\) is dual-feasible and gives \(D_{\min}(C) \ge \frac{36}{11} + \frac{6}{44} = \frac{75}{22} > \frac{10}{3}\).
  \item
    \texttt{((2,0,5),\ (2,0,4),\ (1,0,4))} (\(r_{u^*} = 5\), \(E_{\text{loc}} = 18\), \(e_W = 0\)) and \texttt{((2,1,4),\ (2,0,4),\ (1,1,4))} (\(r_{u^*} = 5\), \(E_{\text{loc}} = 18\), \(e_W = 0\)): setting \(y_{u^*} = 3/22\), \(y_z = 1/11\) (\(z \ne u^*\)), together with the upper-bound dual multiplier \(\beta_{v_1} = 1/11\) for \(d_{v_1} \le 1\) (and \(\beta_z = 0\) for \(z \ne v_1\)) satisfies the constraint at \(v_1\) (\(4 \cdot \frac{1}{11} + 2 \cdot \frac{3}{22} + 5 \cdot \frac{1}{11} - \frac{1}{11} = \frac{12}{11} - \frac{1}{11} = 1\)) and at every other vertex, yielding \[D_{\min}(C) \ge \frac{36}{11} + \frac{5}{22} - \frac{1}{11} = \frac{75}{22} > \frac{10}{3}.\] (Equivalently, keeping \(\beta \equiv 0\) and lowering \(y_{v_1} = 3/44\) gives \(D_{\min}(C) \ge 147/44 > 10/3\).)
  \item
    \texttt{((2,0,4),\ (2,0,4),\ (1,0,4))} (\(r_{u^*} = 5\), \(E_{\text{loc}} = 17\)): if \(e_W \ge 1\), then \(E(C) \ge 18\) and \(y_{u^*} = 3/22, y_z = 1/11, \beta \equiv 0\) gives \(D_{\min}(C) \ge 7/2 > 10/3\). If \(e_W = 0\):

    \begin{itemize}
    \tightlist
    \item
      If some edge from \(v_3\) to \(W\) has weight \(\ge 2\) (to some \(w^* \in W\)), then deleting \(\{v_1, v_2\}\) leaves a star centered at \(v_3\) of degree \(5\), where \(d'_{v_3} = 1\), \(d'_{w^*} = 1/2\), and \(d' = 0\) elsewhere is feasible, giving \(D_{\min}(C - \{v_1, v_2\}) \le 3/2\). With \(y_{u^*} = 3/22, y_z = 1/11, \beta \equiv 0\), \(D_{\min}(C) \ge 73/22\), so \(2\)-drop \(\ge 73/22 - 3/2 = 20/11 > 4/3\).
    \item
      Otherwise all \(4\) edges from \(v_3\) to \(W\) have weight \(1\) (to \(4\) distinct vertices in \(W\)). Since \(M = 7\) while \(r_{u^*} = 5, r_{v_1} = r_{v_2} = 6, r_{v_3} = 5\) and \(e_W = 0\), some vertex \(w_{\max} \in W\) has degree \(7\); as edge weights are \(\le 3\), \(w_{\max}\) must have weights \((3, 3, 1)\) to \((v_1, v_2, v_3)\), consuming \(6\) of the \(8\) total edge weight from \(\{v_1, v_2\}\) to \(W\). The remaining weight \(2\) can reach at most \(2\) of the other \(3\) neighbors of \(v_3\) in \(W\), leaving a degree-\(1\) neighbor \(w_0 \in W\) of \(v_3\). Setting \(y_{u^*} = 3/22\), \(y_{w_0} = 5/22\), \(y_z = 1/11\) elsewhere (\(\beta \equiv 0\)) is dual-feasible and gives \(D_{\min}(C) \ge \frac{34}{11} + \frac{5}{22} + \frac{3}{22} = \frac{38}{11} > \frac{10}{3}\).
    \end{itemize}
  \item
    \texttt{((2,1,4),\ (2,1,4),\ (1,0,4))} (\(r_{u^*} = 5\), \(E_{\text{loc}} = 18\), \(e_W = 0\)):

    \begin{itemize}
    \tightlist
    \item
      If some edge from \(v_3\) to \(W\) has weight \(\ge 2\), then deleting \(\{v_1, v_2\}\) gives \(D_{\min}(C - \{v_1, v_2\}) \le 3/2\) as above, while the uniform dual gives \(D_{\min}(C) \ge 36/11\), so \(2\)-drop \(\ge 36/11 - 3/2 = 39/22 > 4/3\).
    \item
      Otherwise all \(4\) edges from \(v_3\) to \(W\) have weight \(1\). Delete \(\{u^*, v_1\}\), set \(S = \{v_2, v_3\} \cup N_W(v_1)\) and \(W_{\text{far}} = W \setminus N_W(v_1)\), and shift \(d'_z = d^*_z - \alpha\) on \(S\) and \(d'_{w'} = d^*_{w'} + \frac{r_{w', S}}{4}\alpha\) on \(W_{\text{far}}\) with \(\alpha = \frac{1 - x}{8}\). Here \(v_1,v_2\) are the two neighbors of multiplicity two and share the only internal edge, of multiplicity one. Each \(z\in S\) has \(d_z^*\ge(1-x)/4>\alpha\), proving \(d'_z\ge0\). Since \(r_{v_1, W} = 4\) and edge weights are \(\le 3\), \(|N_W(v_1)| \ge 2\) so \(|S| \ge 4\), while \(e(S, W_{\text{far}}) \le r_{v_2, W} + r_{v_3, W} = 8\) (as \(e_W = 0\)), giving \(|S| - e(S, W_{\text{far}})/4 \ge 2\). Every \(z \in S\) lost weight \(\ge 1\) to \(\{u^*, v_1\}\) and has \(r_{z, S} \le 4\) (for \(w \in N_W(v_1)\), \(r_{w, v_2} + r_{w, v_3} \le 3 + 1 = 4\)), so \(4\alpha + r_{z, S}\alpha \le 8\alpha = 1 - x\), and every \(w' \in W_{\text{far}}\) has \(r_{w', S} \le 4\) so \(d'_{w'} \le x + (1 - x)/8 < 1\). Since \(d^*_{v_1} \ge \frac{7}{4}(1 - x)\), the \(2\)-drop is at least \(x + \frac{7}{4}(1 - x) + 2\cdot\frac{1 - x}{8} = 2 - x > 2 - \frac{2}{3} = \frac{4}{3}\).
    \end{itemize}
  \end{enumerate}
\item
  \emph{Step \(k = 3\) (\(n \le 16\), \(D < 4\)):} If any component has \(1\)-drop \(\ge 2/3\), reduce to \(k = 2\); pure unions are closed above. Otherwise some component \(C\) matches one of the \(14\) (\(M = 6\)) or \(51\) (\(M = 7\)) surviving profiles across some \(0 \le e_W \le 2 M + 7 - E_{\text{loc}}\). Deleting \(3\) neighbors \(\{v_1, v_2, v_3\} \subseteq N(u^*)\) and applying Lemma 4.2(2) (for \(|N(u^*)| = 3\), where every surviving profile has \(e_W \le 5\)) or Lemma 4.2(3) (for \(|N(u^*)| = 4\), where \(e_W \le 4\)) yields \(3\)-drop \(\ge 2\) (landing in \(D' < 2\)) on all \texttt{(profile,\ e\_W)} pairs at \(M = 6\) and on all pairs at \(M = 7\) except two cases. The two profiles in order are ((2,0,4),(2,0,4),(1,0,3)) and ((2,0,4),(1,0,4),(1,0,4),(1,0,4)). Their respective neighbor degrees are \((6,6,4)\) and \((6,5,5,5)\). For the prices below the center row is tight since \(4(3/22)+5/11=1\). The neighbor inequalities are \(r_v+r_{u^*v}/2\le7\), valid in both lists, and the other vertices have degree at most seven. Those two remaining \(M = 7\) cases have local edge counts \((E_{\text{loc}} = 16, e_W = 5)\) and \((E_{\text{loc}} = 21, e_W = 0)\) --- both with total edge weight \(E(C) = E_{\text{loc}} + e_W = 21\) and \(r_{u^*} = 5\) --- and both are ruled out by the \(\beta \equiv 0\) dual \(y_{u^*} = 3/22\), \(y_z = 1/11\) (\(z \ne u^*\)), giving \(D_{\min}(C) \ge \frac{42}{11} + \frac{5}{22} = \frac{89}{22} > 4\). \(\square\)
\end{itemize}

\subsection{\texorpdfstring{5. Exhaustive \(t' = 13\) Core Census and Exact Dual Certification}{5. Exhaustive t\textquotesingle{} = 13 Core Census and Exact Dual Certification}}

By Lemma 4.1 and Theorem 4.3, any counterexample BFS \(\mathcal{E}^+\) with \(\nu^*(\mathcal{E}^+) > 13/3\) contains a \(13\)-edge \(5\)-uniform pairwise-intersecting core \(\mathcal{F}' \subseteq \mathcal{F}\) on \(V = \{0, \dots, 23\}\) whose overlap multigraph \(G_K(\mathcal{F}')\) lies in one of three disjoint buckets:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{\(K = 0\)} (linear \(13\)-cores, \(E(G_K) = 0\));
\item
  \textbf{\(K \ge 1\) with strict \(D_{\min}(G_K(\mathcal{F}')) < 2\)};
\item
  \textbf{\(G_K(\mathcal{F}') = 5 K_2(1)\)} (\(D_{\min} = 2\)).
\end{enumerate}

\subsubsection{Overlap-multigraph classification and complete core census}

Exact rational / 128-bit Bareiss simplex enumeration of connected overlap multigraphs (\(r_{uv} \le 3\)) with strict \(D_{\min}(C) < 2\) yields exactly \textbf{\(367\)} connected multigraphs (on \(2\) to \(8\) vertices, max \(E = 9\)), bounded by \(3{,}443\) minimal boundary multigraphs with exact weak-duality certificates \(D_{\min} \ge 2\) (stored in \texttt{attack/solo24/certs/02\_gk\_t13\_D2.txt}). Forming all nonempty disjoint unions on \(\le 13\) vertices with strict \(D_{\min}(G_K) < 2\) produces exactly \textbf{\(498\)} overlap multigraphs.

\emph{(Precision note on the stored file: \texttt{attack/solo24/gk\_t13\_D2.txt} lists \(499\) unions --- all \(498\) strict unions plus one conservative exact equality-boundary union \(P_4(3, 2, 1) \sqcup K_2(1)\) of cost \(D_{\min} = \frac{8}{5} + \frac{2}{5} = 2\), retained because the generator\textquotesingle s rounded lower certificate on \(P_4(3, 2, 1)\) was \(1{,}599{,}999/1{,}000{,}000 < 8/5\). This extra pattern cannot be realized by \(5\)-sets on any vertex count: two \(5\)-sets meeting a third in \(4\) and \(3\) vertices respectively must themselves meet in at least \(4 + 3 - 5 = 2\) vertices (\(r \ge 1\)), contradicting the missing edge of \(P_3(3, 2)\). Consequently, zero equality-boundary cores appear in \texttt{cores\_t13\_D2.txt}; the \(57{,}265\) realized cores in that bucket all have strict \(D_{\min}(G_K) < 2\), realizing \(419\) of the \(498\) strict unions. Other \(D_{\min} = 2\) patterns such as the star \(K_{1,5}(1)\) are likewise excluded because Theorem 4.3 guarantees strict \(D_{\min} < 2\) or \(5 K_2(1)\).)}

Up to vertex and edge isomorphism, there are exactly \textbf{\(58{,}009\)} pairwise-intersecting \(13\)-edge \(5\)-cores on \(\le 24\) labels across the three buckets: \textbf{\(14\)} with \(K = 0\), \textbf{\(57{,}265\)} with \(K \ge 1\) and \(D_{\min}(G_K) < 2\), and \textbf{\(730\)} with \(G_K = 5 K_2(1)\) (stored in \texttt{cores\_t13\_k0.txt}, \texttt{cores\_t13\_D2.txt}, and \texttt{cores\_t13\_5K2.txt}).

Moreover, two independent direct hypergraph enumerations rebuilt all \(58{,}009\) isomorphism classes from scratch without reading any overlap-graph file or imposing Lemma 4.1(2). Indeed, on \(24\) vertices, every \(13\)-edge \(5\)-uniform intersecting family \(\mathcal{F}'\) with \(D_{\min}(G_K(\mathcal{F}')) \le 2\) satisfies \(\Delta := \max_{v \in V} f_v \in \{4, 5, 6, 7\}\) unconditionally:

\begin{itemize}
\tightlist
\item
  \(\Delta \le 3\) is impossible because \(\sum_v f_v = 65\) implies \(\sum_v \binom{f_v}{2} \le 65 < 78 = \binom{13}{2}\);
\item
  \(\Delta \ge 8\) is impossible because for any star \(H_v = G_K(\{p \in \mathcal{F}' : v \in p\})\) of size \(f_v\) and any feasible \(w_p = 1 - d_p \in [0, 1]\), Cauchy--Schwarz over the \(23\) vertices \(u \ne v\) gives \(4 W_v \ge \sum_{u \ne v} S_u^2 \ge \frac{16 W_v^2}{23} \implies W_v \le \frac{23}{4}\), whence \(D_{\min}(G_K) \ge D_{\min}(H_v) \ge f_v - \frac{23}{4} \ge \frac{9}{4} > 2\);
\item
  For the remaining cap in Lemma 4.1(2), suppose \(f_v=6\) and \(L_v=1\). The \(24\) incidences outside \(v\) use all \(23\) other vertices. Exactly one vertex \(u^*\) occurs twice. The first two star edges, after removing \(v,u^*\), leave two disjoint triples. The other four edges, after removing \(v\), leave four disjoint four-sets \(A_3,\dots,A_6\). These six sets partition \(V\setminus\{v,u^*\}\). Each of the seven edges avoiding \(v\) must use at least one point from each \(A_c\). Its fifth point must then be \(u^*\) to meet both of the first two star edges. Thus each meets every star edge exactly once. The overlap graph is \(K_2(1)\sqcup H\) with four additional isolates, where \(H\) is induced by the seven edges avoiding \(v\). For feasible weights of mass \(W\) on \(H\), let \(S_u\) be their sum at \(u\). Multiplying each row of the weight constraints by its edge weight and summing gives \[4W\ \ge\ \sum_{c=3}^6\sum_{u\in A_c} S_u^2\ \ge\ 4W^2/4.\] The first inequality uses the common point \(u^*\), so that each excess intersection is counted exactly by the common points in the four sets. The second follows by Cauchy--Schwarz in each four-set. Consequently \(W\le4\) and \(D_{\min}(G_K)\ge 2/5+(7-4)=17/5>2\).
\end{itemize}

Both scratch enumerations matched all \(58{,}009\) cores by explicit permutations (\(0\) missing, \(0\) duplicates).

\subsubsection{Exact pricing and branch-and-bound dual-tree certificates}

Because \(\mathcal{F}'\) is an arbitrary \(13\)-edge subfamily of \(\mathcal{F}\) (not necessarily all of \(\mathcal{F}\)), any extension edge \(e \in \mathcal{E}^+ \setminus \mathcal{F}'\) may be either an additional \(5\)-set or a set of size \(\ge 6\). Accordingly, for each of the \(58{,}009\) cores \(\mathcal{F}'\), we certify that \textbf{every} pairwise-intersecting family \(\mathcal{E}^+ \supseteq \mathcal{F}'\) consisting of subsets of \(V = \{0, \dots, 23\}\) of size \textbf{\(\ge 5\)} satisfies \(\nu^*(\mathcal{E}^+) \le 13/3\). Let \(\mathcal{T}_{\ge 5}(\mathcal{R}) = \{S \subseteq V : |S| \ge 5,\; S \cap e \ne \emptyset \;\;\forall e \in \mathcal{R}\}\).

The direct table format is one record per line. Each mask \(m_i\) encodes a five-set, \(S\) is the sum of the numerators, and the two vertical bars are literal separators. The tree files use a prefix encoding with one required child followed by one forbidden child.

\begin{lstlisting}
direct    nv m_0 ... m_12 | S/L | y_0 ... y_23
tree      CORE 13 flag id m_0 ... m_12   node   ENDCORE
node      L Lden y_0 ... y_23
       or B mask nw   (W image pi_0 ... pi_23) repeated nw times   node   node
\end{lstlisting}

Here flag is K0 or K1. The ID is local to its shard. A witness gives a relabeling of the 24 vertices carrying the branch edge to its image.

\begin{itemize}
\tightlist
\item
  \textbf{Direct single-dual LP certificates (\texttt{certs/04\_*.txt}):} An explicit integer denominator \(L > 0\) and nonnegative integer price vector \(y \in \mathbb{Z}_{\ge 0}^{24}\) satisfying \[3 \sum_{v=0}^{23} y_v \le 13 L, \qquad \sum_{v \in S} y_v \ge L \quad \text{for every } S \in \mathcal{F}' \cup \mathcal{T}_{\ge 5}(\mathcal{F}').\] By LP weak duality, \(\nu^*(\mathcal{E}^+) \le \frac{1}{L}\sum_{v=0}^{23} y_v \le 13/3\) for every \(\mathcal{E}^+ \subseteq \mathcal{F}' \cup \mathcal{T}_{\ge 5}(\mathcal{F}')\).
\item
  \textbf{Branching certificates (\texttt{certs/05\_bnb\_*.txt}):} When the unrestricted relaxation \(\mathcal{F}' \cup \mathcal{T}_{\ge 5}(\mathcal{F}')\) has fractional matching value \(> 13/3\) (because external candidates in \(\mathcal{T}_{\ge 5}(\mathcal{F}')\) are not mutually required to intersect), a finite binary branching tree tracks a required set \(\text{req}\) and a forbidden set \(\text{forb}\) (both initially empty):

  \begin{itemize}
  \tightlist
  \item
    At each internal branch node \texttt{B} choosing \(e_{\text{pick}} \in \mathcal{T}_{\ge 5}(\mathcal{F}' \cup \text{req}) \setminus (\mathcal{F}' \cup \text{req} \cup \text{forb})\):

    \begin{itemize}
    \tightlist
    \item
      the \texttt{1}-branch assumes \(e_{\text{pick}} \in \mathcal{E}^+\) and updates \(\text{req} \leftarrow \text{req} \cup \{e_{\text{pick}}\}\);
    \item
      the \texttt{0}-branch assumes \(e_{\text{pick}} \notin \mathcal{E}^+\) and forbids \(e_{\text{pick}}\) together with every orbit image \(e_{\text{img}} = \pi(e_{\text{pick}})\) backed by an explicitly stored permutation \(\pi \in S_{24}\) preserving \(\mathcal{F}'\), \(\text{req}\), and \(\text{forb}\) separately as sets (so any counterexample containing \(e_{\text{img}}\) pulls back under \(\pi^{-1}\) to one in the \texttt{1}-branch).
    \end{itemize}
  \item
    Every leaf \texttt{L} supplies an exact integer dual \((L, y_0, \dots, y_{23})\) (\(L > 0, y_v \ge 0\)) with \(3 \sum_{v=0}^{23} y_v \le 13 L\) and \(\sum_{v \in S} y_v \ge L\) for every \(S \in (\mathcal{F}' \cup \text{req}) \cup (\mathcal{T}_{\ge 5}(\mathcal{F}' \cup \text{req}) \setminus \text{forb})\).
  \end{itemize}
\end{itemize}

\subsubsection{\texorpdfstring{Complete certified accounting table (\(t' = 13\), \(|S| \ge 5\), target \(\le 13/3\))}{Complete certified accounting table (t\textquotesingle{} = 13, \textbar S\textbar{} \textbackslash ge 5, target \textbackslash le 13/3)}}

\par\medskip\begingroup\centering\small\setlength{\tabcolsep}{4.4pt}\renewcommand{\arraystretch}{1.15}
\fit{\begin{tabular}{@{}lrrrrrrr@{}}\toprule
Type & Unions & Cores & Direct & Trees & Splits & Leaves & Perm. \\
\midrule
Linear & \(1\) & \(14\) & \(0\) & \(14^*\) & \(246\) & \(260\) & \(508\) \\
\(K>0\), \(D_{\min}<2\) & \(498^\dagger\) & \(57{,}265\) & \(50{,}330\) & \(6{,}935\) & \(36{,}052\) & \(42{,}987\) & \(34{,}418\) \\
\(5K_2(1)\) & \(1\) & \(730\) & \(710\) & \(20\) & \(96\) & \(116\) & \(443\) \\
\textbf{Total} & \textbf{\(500\)} & \textbf{\(58{,}009\)} & \textbf{\(51{,}040\)} & \textbf{\(6{,}969\)} & \textbf{\(36{,}394\)} & \textbf{\(43{,}363\)} & \textbf{\(35{,}369\)} \\
\bottomrule\end{tabular}}\par\endgroup\medskip

\begin{itemize}
\tightlist
\item
  \emph{Storage-format note (\(^*\)):} The split into \(51{,}040\) direct certificates and \(6{,}969\) branching trees is by storage file format; \(7\) of the \(14\) linear (\(K = 0\)) cores in \texttt{05\_bnb\_t13\_k0\_ge5.txt} are \(0\)-branch single-leaf trees. Across all files there are \(51{,}040 + 43{,}363 = 94{,}403\) pricing duals.
\item
  \emph{Union-count note (\(^\dagger\)):} \texttt{gk\_t13\_D2.txt} contains \(499\) entries (\(498\) strict unions plus the single unrealizable \(D_{\min} = 2\) union \(P_4(3, 2, 1) \sqcup K_2(1)\) noted above).
\item
  \emph{Core-identification note:} Cores must be matched by their actual sorted \(13\)-edge bitmask sets, because \texttt{05\_bnb\_t13\_D2\_ge5.txt} concatenates two shards (lines 61147--61148) and restarts its numeric \texttt{CORE} ID counter at \texttt{1}; the \(6{,}935\) edge sets are pairwise distinct and match the core lists in an exact \(1\)-to-\(1\) bijection (\(58{,}009 = 51{,}040 + 6{,}969\), \(0\) missing, \(0\) duplicates).
\end{itemize}

Every one of the \(58{,}009\) cores satisfies \(\nu^*(\mathcal{E}^+) \le 13/3\), contradicting the existence of a counterexample BFS with \(\nu^*(\mathcal{E}^+) > 13/3\). Combining this with Section 2 proves \(\nu^*(24) = 13/3\) and \(L(24) = M_1(24) = 3/13\). \(\blacksquare\)

\panel{Verification}{Checking the finite arguments}
The \href{https://github.com/jbkjr/first-mills/releases/tag/v1.0.0}{verification package}
contains the certificates, the finite checkers, the data credits and a guide.
Enter the \texttt{proof} directory of a fresh extraction and run
\begin{lstlisting}
python3 -Bu run.py
\end{lstlisting}
Use Python 3.11 or later with assertions enabled, a C++20 compiler
(\texttt{clang++} and \texttt{c++} on the path), and a writable temporary
directory. The runner verifies the manifest and runs one suite at a time.
The option \texttt{--only} accepts \texttt{audit}, \texttt{applications}
or one of the five orders. At 17 and 18 the proof data are compressed.
The runner unpacks them before checking the trees. The negative controls
intentionally damage test copies or weaken a check and require rejection.
The readers assume the supplied bounded integers and valid bitmask widths.
For example the order-24 branch files have denominators at most
$127{,}028$ and numerator entries at most $35{,}757$. Check the hashes
before replay. The checks rely on the mathematical reductions in the text. There is no
complete formalization.

\subsection{Data and contributions}
The data for the application checks come from Daniel M. Gordon's
\href{https://doi.org/10.5281/zenodo.24119701}{La Jolla Coverings Repository},
version 1.2.1, November 10, 2026, copyright 2024 Daniel M. Gordon,
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The verification package includes extracted incidence lists, selected
transposed and relabeled constructions and the original attribution
records. Its data notice describes the transformations.

Jack Koch initiated and directed the research. Google Gemini Neon
agents obtained the first solutions. OpenAI GPT, Google Gemini and
Anthropic Claude agents developed the mathematical arguments, implemented
and checked the enumerations, and prepared the manuscript.

\subsection{Selected references}
\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  J. Hall, D. Horsley, and D. R. Stinson, \emph{Bounds on data limits for all-to-all comparison from combinatorial designs}, \emph{Designs, Codes and Cryptography} \textbf{92} (2024), 2863--2879; preprint \href{https://arxiv.org/abs/2309.00213}{\texttt{arXiv:2309.00213}} (v1).
\item
  D. M. Gordon, G. Kuperberg, and O. Patashnik, \emph{New constructions for covering designs}, \emph{Journal of Combinatorial Designs} \textbf{3} (1995), 269--284, \href{https://doi.org/10.1002/jcd.3180030404}{\texttt{doi:10.1002/jcd.3180030404}}.
\item
  D. M. Gordon, \emph{La Jolla Covering Repository} (snapshot v1.2.1, November 10, 2026), Zenodo \href{https://doi.org/10.5281/zenodo.24119701}{\texttt{doi:10.5281/zenodo.24119701}}.
\item
  Z. Füredi, \emph{Covering pairs by \(q^2 + q + 1\) sets}, \emph{Journal of Combinatorial Theory, Series A} \textbf{54} (1990), 248--271, \href{https://users.renyi.hu/~furedi/PUBS3/furedi_084_covering_pairs_JCTA_1990.pdf}{article}.
\item
  B. Guiduli and Z. Király, \href{https://people.cs.uchicago.edu/~laci/students/guiduli.dir/barry-kiraly.pdf\#page=4}{\emph{On intersecting hypergraphs}, p. 4}.
\item
  Philip Morgan Brown, \href{https://doi.org/10.5281/zenodo.24997514}{\emph{A Proof of Füredi's Conjecture on Fractional Matchings of Intersecting Hypergraphs}} and \href{https://github.com/morganb180/ai-covering-designs/tree/e4ecb087c2def43328f7640240eb39cb42caee12/pair-covering-exact-values}{covering examples}.
\item
  T. Valiyaparampil, results for \href{https://hexagonmath.org/2612.04550v1}{fourteen labels}, \href{https://hexagonmath.org/2612.04150v2}{fifteen labels} and \href{https://hexagonmath.org/2612.06675v1}{fifteen blocks}, December 2026.
\item
  Zhiyu Xiong, \href{https://zenodo.org/records/24550537}{\emph{The Covering Number C(61,11,2) Is 39, with a Max-Cut Improvement to Horsley's Covering Bound}, Remark 2.1}, November 2026.
\item
  W. H. Mills, \href{https://combinatorialpress.com/ars/vol8/}{\emph{Covering designs. I. Coverings by a small number of subsets}}, Ars Combinatoria \textbf{8} (1979), 199--315.
\end{enumerate}
\end{document}